\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\FF}{\mathbb{F}}

\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\Ql}{\QQ_\ell}

\newcommand{\Frob}{\mathrm{Frob}}

\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\CT}{\mathrm{CT}}

\newcommand{\ord}{\mathrm{ord}}

\newcommand{\lift}{\mathcal{A}_*}
\newcommand{\extlink}[2]{\href{#1}{#2}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\Cp}{\mathbb{C}_p}
\newcommand{\Zp}{\ZZ_p}
\newcommand{\Qp}{\QQ_p}
\newcommand{\Fq}{\FF_q}
\newcommand{\vp}{v_p}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\inter}{\operatorname{int}}

\newcommand{\Mg}{\mathrm{M}_g}
\newcommand{\DD}{\mathbb{D}}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/notation/begin}{\crefalias{theorem}{notation}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/question/begin}{\crefalias{theorem}{question}}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{notation}{Notation}{Notations}
\Crefname{notation}{Notation}{Notations}
\crefname{computation}{Computation}{Computations}
\Crefname{computation}{Computation}{Computations}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\Crefname{question}{Question}{Questions}

\begin{document}

\title[Circular Frobenius congruences]{Circular Frobenius congruences and slopes below one without ordinarity}

\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}

\author{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\email{vedranmendusic@gmail.com}

\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Circular Frobenius congruences and slopes below one without ordinarity}}
\dedicatory{Research manuscript}
\date{1 January 2027}
\begin{abstract}
For a Laurent polynomial over $\Zp$ with a full-dimensional Newton polytope
and at least one interior lattice point we compare a series of higher
Hasse--Witt matrices with an alternating count on all faces. In degree
$r$ the logarithmic derivative of the determinant gives the count
modulo $p^r$, without an ordinarity, smoothness or nondegeneracy assumption.
The reciprocal determinant recovers the entire factor of slopes below
one after cancellation. For a single interior point of finite height
$k$ there are $k$ such slopes, each $1-1/k$. We extend the result
to mixed truncations and Kummer characters over arbitrary finite fields.
When exactly one shifted point occurs along a character orbit of length
$b$, the corresponding finite-height slope is $1-1/(bk)$.
We apply the formulas to products of trinomial periods and give a trace
recurrence for the rank-ten factor of a reciprocal double octic.
\end{abstract}

\maketitle
\enlargethispage{4pt}
\tableofcontents

\section{Main results}\label{sec:main}

Congruences of Dwork type relate the constant terms of the powers of a Laurent polynomial to the Frobenius
endomorphism of the hypersurface that the polynomial defines. In their classical form they identify one
$p$-adic unit, the unit root, and they need the Hasse invariant to be invertible. The results stated in this
section remove that hypothesis: the object compared with Frobenius is the logarithmic derivative of a
generating series, and the comparison holds modulo $p^r$ in degree $r$ for every prime, ordinary or not.
Theorems~\ref{thm:A} and~\ref{thm:B} are the congruences, Theorems~\ref{thm:C} and~\ref{thm:D} extract the
Frobenius eigenvalues of slope less than one, and Theorem~\ref{thm:E} applies everything to the rank-ten
factor of the reciprocal four-row family of~\cite{SL8,SL9,SL10}. \Cref{thm:F} extends the argument to
arbitrary finite fields and products and bounds the multiplicities of the slopes.

\Cref{thm:kummer} allows nontrivial characters and shifted coefficient spaces whose dimensions may differ from one digit to the next.
\subsection{Setting and notation}\label{ss:setting}
The notation fixed here is used in all statements. Outside the four-row application, $p$ is any prime, $\vp$ is the valuation of
$\Cp$ with $\vp(p)=1$, and $x=(x_1,\dots,x_n)$ with $n\ge1$. For a Laurent polynomial
$g=\sum_{w\in\ZZ^n}g_wx^w\in\Zp[x_1^{\pm1},\dots,x_n^{\pm1}]$ write
\[
 [x^w]g=g_w,\qquad \CT(g)=g_0,\qquad \supp(g)=\{w:\ g_w\neq0\},\qquad \Delta(g)=\operatorname{conv}\supp(g)\subset\RR^n ,
\]
and, for a face $\tau$ of the Newton polytope $\Delta(g)$, let $g_\tau=\sum_{w\in\tau}g_wx^w$ be the part of $g$
supported on $\tau$; the polytope itself is counted as a face, so $g_{\Delta(g)}=g$. The reduction of $g$
modulo $p$ is $\bar g\in\FF_p[x^{\pm1}]$.

The standing assumption on $f\in\Zp[x^{\pm1}]$ is
\begin{equation}\label{eq:standing}
 \Delta:=\Delta(f)\ \text{has dimension } n,\qquad J:=\inter(\Delta)\cap\ZZ^n\neq\varnothing,\qquad g:=\#J .
\end{equation}
The \emph{higher Hasse--Witt matrices} of $f$, in the terminology of~\cite{VlasenkoHHW}, are
\begin{equation}\label{eq:alpha}
 \alpha_s=\bigl([x^{p^su-v}]\,f^{\,p^s-1}\bigr)_{u,v\in J}\in\Mg(\Zp)\quad(s\ge0),\qquad
 \cA(t)=\sum_{s\ge0}\alpha_st^s\in\Mg(\Zp[[t]]),
\end{equation}
so that $\alpha_0$ is the identity and $\det\cA(t)\in1+t\Zp[[t]]$. The numbers $b_r(f)\in\Zp$ are defined by
\begin{equation}\label{eq:br}
 t\frac{d}{dt}\log\det\cA(t)=\sum_{r\ge1}b_r(f)\,t^r .
\end{equation}
When $g=1$ and $A_s$ denotes the single entry of $\alpha_s$, \eqref{eq:br} is the recursion
\begin{equation}\label{eq:brscalar}
 b_r(f)=rA_r-\sum_{j=1}^{r-1}b_j(f)A_{r-j},\qquad\text{e.g.}\quad b_1=A_1,\quad b_2=2A_2-A_1^2,\quad
 b_3=3A_3-3A_1A_2+A_1^3 .
\end{equation}
For any scalar sequence $A=(A_s)_{s\ge0}$ with $A_0=1$, write $b_j(A)$ for the
coefficient of $t^j$ in $t(d/dt)\log(\sum_{s\ge0}A_st^s)$, so \eqref{eq:brscalar} applies verbatim.
On the arithmetic side, for $q=p^r$ and a nonempty face $\tau$ of $\Delta$ put
\begin{equation}\label{eq:Ncal}
 N_\tau(q)=\#\{x\in(\Fq^\times)^n:\ \bar f_\tau(x)=0\},\qquad
 \cN_r(f)=(-1)^n-\sum_{\varnothing\ne\tau\le\Delta}(-1)^{\dim\tau}N_\tau(p^r)\in\ZZ ,
\end{equation}
the sum being over all nonempty faces, $\Delta$ included. If $\bar f_\tau=0$ then $N_\tau(q)=(q-1)^n$.

\subsection{The circular trace congruence}\label{ss:thmA}
The first result compares the two sequences just defined. Its proof expands a trace of a Cartier-type matrix
along the digits of $p^r-1$ arranged on a circle, whence the name.

\begin{maintheorem}[Circular trace congruence]\label{thm:A}
Let $p$ be a prime and let $f\in\Zp[x_1^{\pm1},\dots,x_n^{\pm1}]$ satisfy~\eqref{eq:standing}. Then, for
every $r\ge1$,
\begin{equation}\label{eq:thmA}
 \boxed{\;[t^r]\,t\frac{d}{dt}\log\det\Bigl(\sum_{s\ge0}\alpha_st^s\Bigr)\equiv
 (-1)^n-\!\!\sum_{\varnothing\ne\tau\le\Delta}\!\!(-1)^{\dim\tau}\,\#\{x\in(\FF_{p^r}^\times)^n:\bar f_\tau(x)=0\}
 \!\!\pmod{p^r}.}
\end{equation}
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{ss:proofA}.\par

No condition is imposed on $\alpha_1$, on the reduction of $f$ (vertex coefficients may vanish modulo $p$), or
on the singularities of the hypersurface. If no face polynomial reduces identically to zero and $\overline Z_f$ is the
closure of $\{\bar f=0\}$ in the projective toric variety of $\Delta$, the orbit decomposition gives
$\cN_r(f)\equiv(-1)^n\bigl(1-\#\overline Z_f(\FF_{p^r})\bigr)$ modulo $p^r$
(\cref{rem:toric}). For a smooth geometrically connected closure of genus $g$ in a toric surface, \eqref{eq:thmA} reads
$b_r\equiv\Tr(\Frob^r\mid H^1)$ modulo $p^r$.

\subsection{Truncated sums}\label{ss:thmB}
Periods are usually truncated additively. The second result says that the truncations
$\sum_{k<p^s}\Lambda^k$ of the geometric series $1/(1-\Lambda)$ obey the same congruence as the powers of
$f=1-\Lambda$.

\begin{maintheorem}[Truncated sums]\label{thm:B}
Let $p$ be a prime and let $\Lambda\in\Zp[x_1^{\pm1},\dots,x_n^{\pm1}]$ have an $n$-dimensional Newton
polytope $\Delta$ containing the origin in its interior; let $J=\inter(\Delta)\cap\ZZ^n$, $g=\#J$, and
\[
 \varphi_s=\Bigl([x^{p^su-v}]\sum_{k=0}^{p^s-1}\Lambda^k\Bigr)_{u,v\in J}\in\Mg(\Zp),\qquad
 \Phi(t)=\sum_{s\ge0}\varphi_st^s .
\]
Then $\Delta(1-\Lambda)=\Delta$ and, for every $r\ge1$,
\begin{equation}\label{eq:thmB}
 [t^r]\,t\frac{d}{dt}\log\det\Phi(t)\;\equiv\;\cN_r(1-\Lambda)\pmod{p^r}.
\end{equation}
In particular, if the origin is the only interior lattice point and $F_s=\sum_{k=0}^{p^s-1}\CT(\Lambda^k)$,
$B_s=\CT\bigl((1-\Lambda)^{p^s-1}\bigr)$, then both sequences $A=F$ and $A=B$ satisfy
\[
 rA_r-\sum_{j=1}^{r-1}b_j(A)A_{r-j}\;\equiv\;\cN_r(1-\Lambda)\pmod{p^r}\qquad(r\ge1).
\]
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{ss:proofB}.\par

\subsection{Slopes below one and congruences of Atkin--Swinnerton-Dyer type}\label{ss:thmC}
The third result converts the congruence for traces into a statement about eigenvalues. By Dwork's
rationality theorem~\cite{DworkRat} the integers $\cN_r(f)$ are power sums: there are nonzero algebraic
numbers $\omega_i$ and signs $\varepsilon_i\in\{\pm1\}$, finite in number, with
\begin{equation}\label{eq:Zf}
 \cN_r(f)=\sum_i\varepsilon_i\omega_i^r\quad(r\ge1),\qquad
 Z_f(t):=\exp\Bigl(\sum_{r\ge1}\cN_r(f)\frac{t^r}{r}\Bigr)=\prod_i(1-\omega_it)^{-\varepsilon_i}\in\QQ(t).
\end{equation}
Fix an embedding $\Qbar\hookrightarrow\Cp$ and let
\begin{equation}\label{eq:Qf}
 Q_f(t)=\prod_{\vp(\omega_i)<1}(1-\omega_it)^{\varepsilon_i}\in\Qp(t)
\end{equation}
be the part of $Z_f(t)^{-1}$ of slope less than one; it does not depend on the embedding.

\begin{maintheorem}[Structure]\label{thm:C}
In the situation of \cref{thm:A}, or of \cref{thm:B} with $f=1-\Lambda$ and $\Phi$ in place of $\cA$:
\begin{enumerate}
\item $\cA(t)^{-1}=1-I(t)$ with $I(t)=\sum_{h\ge1}I_ht^h$ and
 \begin{equation}\label{eq:Ih}
  I_h\in p^{\,h-1}\Mg(\Zp)\qquad(h\ge1);
 \end{equation}
 in particular $\det\cA(t)^{-1}=\det(1-I(t))$ converges on the open disc $\DD=\{t\in\Cp:\ |t|<p\}$.
\item $Q_f$ is a polynomial with $Q_f\in1+t\Zp[t]$, and
 \begin{equation}\label{eq:unit}
  \boxed{\;\det\cA(t)\cdot Q_f(t)\in1+pt\,\Zp[[pt]].\;}
 \end{equation}
\item The zeros of $\det\cA(t)^{-1}$ in $\DD$, counted with multiplicity, are exactly the zeros of $Q_f$, that
 is, the reciprocals of the $\omega_i$ of slope less than one that survive cancellation in~\eqref{eq:Qf}.
\item Write $Q_f(t)=\sum_{i=0}^{k}\pi_it^i$ and $\det\cA(t)=\sum_{s\ge0}\delta_st^s$, with $\delta_s=0$ for
 $s<0$. Then
 \begin{equation}\label{eq:ASD}
  \sum_{i=0}^{k}\pi_i\,\delta_{s-i}\equiv0\pmod{p^s}\qquad\text{for every }s\ge1 .
 \end{equation}
\end{enumerate}
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{ss:proofC}.\par

For $g=1$ the congruence~\eqref{eq:ASD} is $A_s+\pi_1A_{s-1}+\dots+\pi_kA_{s-k}\equiv0$ modulo $p^s$: the
constant terms obey the recursion of the slope-less-than-one part of Frobenius, to precision $p^s$ at height
$s$, as in the congruences of Atkin and Swinnerton-Dyer~\cite{ASD}.

\subsection{One interior point: the height}\label{ss:thmD}
When $\Delta$ has a single interior lattice point the polygon of the scalar series $1-I(t)$ can be read off
from~\eqref{eq:Ih}, and the slope-less-than-one part is completely determined by one integer.

\begin{maintheorem}[Height]\label{thm:D}
In the situation of \cref{thm:C} assume $g=1$. Write $A_s$ for the entry of $\alpha_s$ (or $\varphi_s$), identify $I_h$ with its single entry, and put
\[
 k=\min\{h\ge1:\ \vp(I_h)=h-1\}\in\{1,2,3,\dots\}\cup\{\infty\}.
\]
\begin{enumerate}
\item If $k<\infty$ then $Q_f$ has degree $k$ and all its reciprocal roots have valuation $(k-1)/k$. If
 $k=\infty$ then $Q_f=1$.
\item For all $s\ge0$ one has $\vp(A_s)\ge\lceil s(k-1)/k\rceil$ (read $\vp(A_s)\ge s$ if $k=\infty$); and if
 $k<\infty$ then, for every $t\ge1$,
 \[
  \vp(A_{kt})=(k-1)t,\qquad A_{kt}\equiv I_k^{\,t}\pmod{p^{(k-1)t+1}} .
 \]
\item $b_h\equiv hI_h$ modulo $p^h$ for $1\le h\le k$. Hence, if $k<\infty$ and $p\nmid k$, then $k$ is the least
 $h$ with $\vp(\cN_h(f))=h-1$, and $\vp(\cN_h(f))\ge h$ for $h<k$.
\item If $k=1$, that is, if $A_1$ is a unit, then all $A_s$ are units, $Q_f(t)=1-\omega t$ with
 $\omega\in\Zp^\times$, and $A_s\equiv\omega A_{s-1}$ modulo $p^s$ for all $s\ge1$.
\end{enumerate}
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{ss:proofD}.\par

Part~(4) is the classical situation of Dwork's congruences. In parts~(1)--(3) the number $k$ plays the role of
the height of the one-dimensional formal group attached to the interior point (\cref{rem:honda}); the theorem
computes it from constant terms.

\subsection{The reciprocal four-row family}\label{ss:thmE}
The application concerns the family of~\cite{SL8,SL9,SL10}. Fix ordered pairs of nonzero rational numbers
$(a_i,b_i)$, $1\le i\le4$, with $a_i\ne b_i$, $\mathfrak{a}_i=a_ib_i$, $\prod_i\mathfrak{a}_i=1$ and $\prod_is_i\ne1$ for every choice
$s_i\in\{a_i,b_i\}$. Put
\begin{equation}\label{eq:family}
\begin{gathered}
 b_i'=\frac{a_i+b_i}{2},\qquad \xi_i=\frac{(a_i-b_i)^2}{16},\qquad l_i(X)=X+b_i'+\frac{\xi_i}{X},\\
 L=\prod_{i=1}^4l_i(X_i),\qquad H_k=\CT(L^k)=\prod_{i=1}^4T_k(b_i',\xi_i),
\end{gathered}
\end{equation}
where $T_k(b,c)=[z^k](z^2+bz+c)^k$, and
\[
 F_s=\sum_{k=0}^{p^s-1}H_k,\qquad B_s=\CT\bigl((1-L)^{p^s-1}\bigr)=\sum_{k=0}^{p^s-1}(-1)^k\binom{p^s-1}{k}H_k .
\]
Here $\Frob_p$ denotes geometric Frobenius. In degree three on the
smooth product cover, take the subspace on which each of the four
deck sign changes acts by $-1$. Write $W$ and $V^+$ for the minus
and plus eigenspaces of lifted inversion on this subspace, with
the product of the four chosen square roots of $\mathfrak a_i$
equal to one. Their ranks are ten and two by
\cite[Theorem~3.1]{SL10} and comparison, as detailed in
\cref{ss:inputs}. We use their $\ell$-adic realisations,
$\ell\ne p$, for Frobenius traces.
Call an odd prime $p$ \emph{good} if $a_i,b_i,a_i-b_i$ are $p$-adic units
and $\prod_is_i\not\equiv1$ modulo $p$ for all choices. The good model is the one of~\cite{SL9,SL10}. For a good prime let $w_r=\Tr(\Frob_p^r\mid W)\in\ZZ$ and
$\det(1-t\,\Frob_p\mid W)=\sum_{i=0}^{10}c_it^i\in\ZZ[t]$.

\begin{maintheorem}[Rank-ten factor]\label{thm:E}
Let $p$ be a good prime of the reciprocal four-row family and let $A$ denote either of the sequences $F$, $B$.
\begin{enumerate}
\item For every $r\ge1$,
 \[
  rA_r-\sum_{j=1}^{r-1}b_j(A)A_{r-j}\;\equiv\;\Tr(\Frob_p^r\mid W)\pmod{p^r}.
 \]
\item For every $s\ge1$, with $A_0=1$ and $A_j=0$ for $j<0$,
 \begin{equation}\label{eq:orderten}
  \boxed{\;\sum_{i=0}^{10}c_i\,A_{s-i}\equiv0\pmod{p^s}.\;}
 \end{equation}
\item Let $k$ be the least $h\in\{1,\dots,5\}$ with $\vp(A_h)=h-1$, if there is one. This test gives
 the same result with $c_h$ in place of $A_h$, and also with $w_h$ when $p\ge7$. For finite $k$,
 $\Frob_p$ has exactly $k$ eigenvalues on $W$ of slope less than one, all of slope $(k-1)/k$; exactly $k$ of
 slope greater than two, all of slope $(2k+1)/k$; the remaining $10-2k$ slopes lie in $[1,2]$; and
 $\vp(F_{kt})=\vp(B_{kt})=(k-1)t$ for all $t\ge1$. If there is no such $h$, all slopes lie in $[1,2]$ and
 $\vp(F_s),\vp(B_s)\ge s$ for all $s$.
\item If $p\nmid w_1$ then $W$ has a unique unit root $\alpha_p\in\Zp^\times$, the $F_s$ and $B_s$ are units,
 and
 \[
  \frac{F_s}{F_{s-1}}\equiv\frac{B_s}{B_{s-1}}\equiv\alpha_p\pmod{p^s}\qquad(s\ge1).
 \]
\end{enumerate}
The finite-field identity behind~(1) holds for any number $d\ge1$ of rows, with no reciprocity condition:
form $L,F_s,B_s$ by the same rules with $d$ in place of four. Then for odd $p$, $a_i\ne b_i$ in $\FF_p^\times$, any lifts to $\Zp$, $q=p^r$, and $e_j$ the elementary symmetric functions of
the quadratic characters $\eta_q(a_ib_i)$ (extended by $\eta_q(0)=0$),
\begin{equation}\label{eq:drows}
 b_r(A)\equiv(-1)^{d-1}\sum_{\substack{z\in(\Fq^\times)^d\\ z_1\cdots z_d=1}}\ \prod_{i=1}^d\eta_q\bigl((1-a_iz_i)(1-b_iz_i)\bigr)
 \;-\;\sum_{j=1}^{d-1}e_j\pmod{p^r}.
\end{equation}
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{ss:proofE}.\par

For the rational fibre $\lift=((1,2),(1,-9),(1,\tfrac79),(\tfrac17,-\tfrac12))$ the statements have been
tested numerically (\cref{sec:family}): every prime $11\le p\le 100\,000$ has height one except $p=2693$, where
$k=2$, so that $\vp(F_{2t})=\vp(B_{2t})=t$ for all $t$; and the precision $p^s$ in part~(4) cannot be raised to
$p^{s+1}$, already at $p=11$.

\subsection{Arbitrary finite fields and mixed products}\label{ss:thmF}
Fix any prime $p$, $a\ge1$, $Q=p^a$, $\mathcal O=\mathbf W(\FF_Q)$, the unramified ring of Witt vectors, and write
$\sigma$ for its automorphism lifting $x\mapsto x^p$. For each of finitely many factors choose a lattice
polytope $\Delta_j$ in $\RR^n$ and one of the following rules over $\mathcal O$:
\[
\begin{array}{c|l|l}
 &\text{support condition}&G_{j,s}\\ \hline
 \text{power}&\supp f_j\subseteq\Delta_j& f_j^{p^s-1}\\
 \text{sum}& f_j=1-\Lambda_j,\quad\{0\}\cup\supp\Lambda_j\subseteq\Delta_j
    &\displaystyle\sum_{b=0}^{p^s-1}\Lambda_j^b .
\end{array}
\]
Only $\Delta=\sum_j\Delta_j$ must have dimension $n$. Put $f=\prod_j f_j$, $J=\inter(\Delta)\cap\ZZ^n$,
$g=\#J$ and allow $g=0$ with empty determinant one. In~\eqref{eq:Ncal} take the faces of this chosen
$\Delta$ and fields $\FF_{Q^r}$, writing $\cN^{(Q)}_r$ for the result. In~\eqref{eq:Zf}--\eqref{eq:Qf}
use these counts and retain the reciprocal roots with \emph{normalised} slope $\lambda=\vp(\omega)/a<1$
after cancellation. Denote this part of the inverse zeta function by $P(T)$.

Use $a$ copies of $\mathcal O^J$ numbered by $c\in\ZZ/a$. Put
\[
 \gamma_s=\left([x^{p^su-v}]\prod_jG_{j,s}\right)_{u,v\in J},\qquad
 \boldsymbol\Gamma(z)=\sum_{s\ge0}\boldsymbol\gamma_s z^s,\qquad
 (\boldsymbol\gamma_s)_{c+s,c}=\sigma^c(\gamma_s),
\]
with all other blocks zero. Thus each coefficient advances the copy index by its degree.
\begin{maintheorem}[Finite fields]\label{thm:F}
In this setting the following assertions hold.
\begin{enumerate}
\item There is a unique $S(T)\in1+T\Zp[[T]]$ with $S(z^a)=\det(\boldsymbol\Gamma(z)^{-1})$, and
\[
 -[T^r]\,T\frac{S'(T)}{S(T)}\equiv\cN^{(Q)}_r\pmod{p^{ar}}\qquad (r\ge1).
\]
\item $P\in1+T\Zp[T]$ and $S=P\,U$ with $U\in1+QT\Zp[[QT]]$. Writing $P=\sum_i\pi_iT^i$,
for $g>0$ we also have the entrywise congruence
\[
 \sum_i\pi_i\gamma_{s-ai}\equiv0\pmod {p^{\max(0,s-ag+1)}\mathcal O}\quad (s\ge0),\qquad \gamma_j=0\ (j<0).
\]
\item If $m_\lambda$ is the multiplicity of a distinct slope $\lambda$ of $P$, then
\[
 m_\lambda(1-\lambda)\in\ZZ_{>0},\qquad \sum_{\lambda<1}m_\lambda(1-\lambda)\le g .
\]
In particular at most $g$ distinct slopes occur below one.
\item If $g=1$, set $A_s=\gamma_s$ and $k=\min\{s\ge1:\vp(A_s)=s-1\}$ with $\min\varnothing=\infty$.
For infinite $k$, $P=1$ and $\vp(A_s)\ge s$. Otherwise $P$ has degree $k$ with sole slope
$(k-1)/k$, $\vp(A_s)\ge\lceil s(k-1)/k\rceil$ with equality for multiples of $k$, and
\[
 \pi_k\equiv(-1)^{\gcd(a,k)}\,N_{\mathcal O/\Zp}(A_k)\pmod{p^{a(k-1)+1}}.
\]
\end{enumerate}
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{sec:finite}.\par
No nonsingularity or ordinarity condition appears here. In particular the bound in (3) applies to the
alternating count even when some entire faces reduce to zero. For $a=1$ the matrix congruence in (2)
complements the determinant congruence~\eqref{eq:ASD}.

\subsection{Kummer characters and moving interior points}\label{ss:kummersetup}
We keep the fields, factors and polytopes of \cref{ss:thmF}.
For each power factor choose $\theta_j\in(0,1]\cap\QQ$, and set $\theta_j=1$ for
each sum factor. Choose $\beta\in[0,1)^n\cap\QQ^n$. All denominators must divide $Q-1$.
Let $b$ be the orbit length of $(\theta,\beta)$ modulo one under multiplication by $p$.
Thus $b\mid a$. Write $\theta_{j,c}$ and $\beta_c$ for the representatives in the same
intervals of $p^{-c}\theta_j$ and $p^{-c}\beta$ modulo one, with inverse powers taken on
the subgroup of denominator dividing $Q-1$. Put
\[
 \mathcal P_c=\sum_j\theta_{j,c}\Delta_j,\qquad
 J_c=\inter(\mathcal P_c)\cap(\beta_c+\ZZ^n),\quad
 g_c=\#J_c,\quad D=\sum_{c=0}^{b-1}g_c,\quad B=(a/b)D.
\]
The weighted polytope $\mathcal P_c$ belongs to copy $c$, whereas $\Delta_j$ belongs to factor $j$. The $J_c$ need not have the same size. Define
\[
 \begin{aligned}
 G_{c,s}&=\prod_{j\ {\rm power}} f_j^{\,p^s\theta_{j,c+s}-\theta_{j,c}}
           \prod_{j\ {\rm sum}}\bigg(\sum_{i=0}^{p^s-1}\Lambda_j^i\bigg),\\
 \gamma_{c,s}&=\big([x^{p^s u-v}]G_{c,s}\big)_{u\in J_{c+s},\,v\in J_c},\\
 \boldsymbol\Gamma(z)&=\sum_{s\ge0}\boldsymbol\gamma_s z^s,\qquad
 (\boldsymbol\gamma_s)_{c+s,c}=\sigma^c\gamma_{c,s}
             \qquad (c\in\ZZ/a).
 \end{aligned}
\]
All other blocks vanish. The exponents of the $f_j$ are nonnegative integers, and
$p^su-v$ is integral. A common exposing form for a nonempty face $\tau$ of
$\mathcal P_0$ gives faces $\tau_j$ of the $\Delta_j$. Since every weight is positive,
these faces depend only on $\tau$. For $q=Q^r$ write $[y]$ for the Teichm\"uller lift
of $y\in\FF_q$, with $[0]=0$, and define
\begin{equation}\label{eq:kummer-count}
 C_r=\sum_{\varnothing\ne\tau\le\mathcal P_0}(-1)^{\dim\tau}
 \sum_{x\in(\FF_q^\times)^n}
 [x]^{-(q-1)\beta}\prod_j
 [(\bar f_j)_{\tau_j}(x)]^{(q-1)\theta_j}.
\end{equation}
In the untwisted case this gives the counts of \cref{thm:F} modulo $q$.
Let $P$ denote the normalised slope-$<1$ part of
$\exp(-\sum_{r\ge1} C_rT^r/r)$ after cancellation, and
$\mathcal O_b=\mathbf W(\FF_{p^b})$.

\begin{maintheorem}[Kummer characters]\label{thm:kummer}
For these data one has the following statements.
\begin{enumerate}
\item There is a unique $S(T)\in1+T\mathcal O_b[[T]]$ such that
\[
 S(z^a)=\det(\boldsymbol\Gamma(z)^{-1}),\qquad
 -[T^r]\,T S'(T)/S(T)\equiv C_r\pmod {p^{ar}}\quad (r\ge1).
\]
\item $P=\sum_i\pi_iT^i\in1+T\mathcal O_b[T]$ and $S/P\in 1+QT\mathcal O_b[[QT]]$.
For $B>0$, $s\ge0$ and every $c$, with negative-index matrices read as zero,
\[
 \sum_{i\ge0}\pi_i\,\sigma^c\gamma_{c,s-ai}
       \equiv0\pmod{p^{\max(0,s-B+1)}\mathcal O}.
\]
\item For every distinct normalised slope $\lambda$ of $P$ of multiplicity $m_\lambda$,
\[
 b\,m_\lambda(1-\lambda)\in\ZZ_{>0},\qquad
 \sum_{\lambda<1}m_\lambda(1-\lambda)\le D/b.
\]
In particular $D=0$ forces $P=1$. For $D=1$, let $c_*$ be the unique active index modulo
$b$, put $A_h=\gamma_{c_*,bh}$ and $k=\min\{h\ge1:\vp(A_h)=bh-1\}$, with empty minimum
infinite. If $k=\infty$, then $P=1$. Otherwise $P$ has precisely $k$ reciprocal roots
counted with multiplicity, all of normalised slope $1-1/(bk)$.
\end{enumerate}
\end{maintheorem}
\par\noindent\textit{Proof.} See \cref{sec:kummer}.\par

The bound uses the average number of shifted interior points over the orbit. It applies
even when some copies have no points at all. For the untwisted weights, $b=1$ and
$D=g$. The signed counts then differ from those of \cref{thm:F} by
$(Q^r-1)^n-(-1)^n$, a linear combination of powers of positive powers of $Q$,
so the same low-slope factor is obtained.

\subsection{Comparison with earlier results}\label{ss:compare}
The statements above are measured against four groups of results.

\emph{Dwork congruences for constant terms.} For a Laurent polynomial $\Lambda$ whose Newton polytope has the
origin as its only interior lattice point, Samol and van Straten~\cite{SvS} and Mellit and
Vlasenko~\cite{MV} proved congruences modulo $p^s$ between the truncations of $\sum_k\CT(\Lambda^k)t^k$,
following Dwork~\cite{DworkCycles}; these give the $p$-adic analytic continuation of the ratio
$F(t)/F(t^p)$ and are the basis of the computation of unit roots, at the points where the first truncation is a
unit. At the specialisation $t=1$, part~(4) of \cref{thm:D} gives the resulting congruences
$F_s\equiv\omega F_{s-1}$ modulo $p^s$ together with the identification of $\omega$ with the Frobenius
eigenvalue of slope zero of the point count~\eqref{eq:Ncal}, by an elementary argument; parts~(1)--(3) and
\cref{thm:C} treat the points where $F_1$ is \emph{not} a unit, where the single unit is replaced by the $k$
eigenvalues of slope $(k-1)/k$ for finite height $k$.
At infinite height the factor below slope one is trivial.

\emph{Dwork crystals and higher Hasse--Witt matrices.} Vlasenko~\cite{VlasenkoHHW} proved congruences between
higher Hasse--Witt matrices which yield limits of successive matrix quotients (allowing for the
transpose convention and a Frobenius lift) when the Hasse--Witt matrix
$\alpha_1$ is invertible, and Beukers and Vlasenko~\cite{BV1,BV2} identified limits of this kind with the
Frobenius matrix of the unit-root crystal, under the same invertibility condition. \Cref{thm:A,thm:C} make no
such assumption: the generating series $\cA(t)$ replaces the quotients, and what is recovered is the whole part
of slope less than one, of which the unit-root part is visible modulo $p$ through
$Q_f(t)\equiv\det(1-t\alpha_1)$.

\emph{Formal groups.} For smooth complete intersections and double covers that lift to characteristic zero,
Stienstra~\cite{Stienstra} described the Artin--Mazur formal groups~\cite{ArtinMazur} by constant terms, and
congruences of Atkin--Swinnerton-Dyer type follow from the comparison of formal groups with crystalline
cohomology~\cite{StienstraBeukers}. \Cref{thm:C}(4) and \cref{thm:D} give such congruences, and the height, for
every Laurent polynomial satisfying~\eqref{eq:standing}, by manipulations of power series only: smoothness,
nondegeneracy and liftability are not used, and several interior points are allowed.

The finite-field matrix recurrence has an important precedent. In the smooth hypersurface setting
Vlasenko~\cite[equations~(19)--(20)]{VlasenkoHHW} recalls Stienstra's matrix congruence for the full
middle characteristic polynomial with a constant loss of precision. Our comparison in \cref{thm:F}
uses an alternating face count, allows mixed truncations, and gives the explicit loss $ag-1$ on entries
and no loss on the logarithmic derivative. The formulations involve different polynomials.

\emph{The four-row family.} In~\cite[equation~(5)]{SL9} the first truncation $F_1$ is shown to be congruent
modulo $p$ to the Frobenius trace of the middle character. \Cref{thm:E} gives the trace of $\Frob_p^r$ on the
rank-ten factor modulo $p^r$ for every $r$, the order-ten recursion~\eqref{eq:orderten}, the unit root to every precision in the ordinary case, and the slopes below one at every good prime.
\section{Proof strategy and dependencies}\label{sec:method}

The prime-field argument uses the Euler relation for convex polytopes, Newton polygons of $p$-adic power
series and Dwork's rationality theorem. The application to the double octic also uses \cref{prop:inputs}.
The logical structure for Theorems A--E is displayed in \cref{fig:deps}. An arrow means
``is used in the proof of''.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  box/.style={draw, rounded corners=2pt, align=center, font=\scriptsize, inner sep=2.5pt,
              text width=31mm, minimum height=9mm},
  main/.style={draw,fill=black!5, very thick, rounded corners=2pt, align=center, font=\footnotesize, inner sep=3pt,
               text width=19mm, minimum height=9mm},
  inp/.style={box, dashed,draw=citeblue},
  >={Stealth[length=2mm]}]
\node[box]  (frob)    at (0,0)       {Frobenius defects $R_a$\\ \cref{lem:Ra,lem:telescope}};
\node[box]  (faces)   at (3.9,0)     {Faces, Teichm\"uller points\\ \cref{lem:face,lem:facesum,lem:teich}};
\node[box]  (cartier) at (7.8,0)     {Cartier matrices $M^{(j)}$\\ \cref{lem:powers}};
\node[inp]  (euler)   at (11.7,0)    {Euler relation\\ \cite{Ziegler}};
\node[box]  (blocks)  at (0,-1.7)    {Linear blocks\\ \cref{prop:blocks}};
\node[box]  (resc)    at (3.9,-1.7)  {Rescaling on the circle\\ \cref{lem:rescale}};
\node[box]  (trace)   at (9.75,-1.7) {Trace $\equiv\cN_r$ modulo $p^j$\\ \cref{prop:trace}};
\node[box]  (Ih)      at (0,-3.4)    {$\cA^{-1}=1-I$,\ \ $p^{h-1}\mid I_h$\\ \cref{cor:inverse}};
\node[box]  (circ)    at (3.9,-3.4)  {Circular expansion\\ \cref{prop:circular}};
\node[inp]  (newton)  at (0,-5.1)    {Newton polygons\\ \cite{Koblitz}};
\node[main] (A)       at (3.9,-5.1)  {\cref{thm:A}};
\node[main] (B)       at (7.8,-5.1)  {\cref{thm:B}};
\node[box]  (digits)  at (11.7,-5.1) {Digit sums\\ \cref{lem:digitsum}};
\node[box]  (comp)    at (0,-6.8)    {Comparison principle\\ \cref{prop:comparison}};
\node[main] (C)       at (3.9,-6.8)  {\cref{thm:C}};
\node[inp]  (dwork)   at (0,-8.5)    {Dwork rationality\\ \cite{DworkRat}};
\node[main] (D)       at (3.9,-8.5)  {\cref{thm:D}};
\node[main] (E)       at (8.6,-8.5)  {\cref{thm:E}};
\node[inp]  (sl)      at (11.9,-8.5) {Trace formulas\\ \cite{SL9,SL10}};
\draw[->] (frob) -- (blocks);
\draw[->] (frob.south east) -- (resc.north west);
\draw[->] (faces) -- (resc);
\draw[->] (faces.south east) -- (trace.north west);
\draw[->] (cartier.south) -- ([xshift=-5mm]trace.north);
\draw[->] (euler.south) -- ([xshift=6mm]trace.north);
\draw[->] (blocks) -- (Ih);
\draw[->] (blocks.south east) -- (circ.north west);
\draw[->] (resc) -- (circ);
\draw[->] (circ) -- (A);
\draw[->] (circ.south east) -- (B.north west);
\draw[->] (trace.south west) -- (A.north east);
\draw[->] ([xshift=-2mm]trace.south) -- ([xshift=3mm]B.north);
\draw[->] (digits) -- (B);
\draw[->] (Ih.south east) -- (C.north west);
\draw[->] (newton) -- (comp);
\draw[->] (comp) -- (C);
\draw[->] (A) -- (C);
\draw[->] (B.south west) -- (C.north east);
\draw[->] (dwork.north east) -- (C.south west);
\draw[->] (C) -- (D);
\draw[->] (C.south east) -- (E.north west);
\draw[->] (D) -- (E);
\draw[->] ([xshift=2mm]B.south) -- ([xshift=-1mm]E.north);
\draw[->] (sl) -- (E);
\end{tikzpicture}
\caption{Dependencies between the results. Dashed boxes are external inputs; thick boxes are the main
theorems.}\label{fig:deps}
\end{figure}

The mechanism is the following. Writing $p^s-1=(p-1)(1+p+\dots+p^{s-1})$ expresses $f^{p^s-1}$ as a product
over the $s$ digit positions of the powers $(f^{p-1})^{p^i}$. Each power differs from its Frobenius twist by
terms divisible by increasing powers of $p$ (\cref{lem:Ra}); expanding, a configuration of ``defects'' cuts the
positions into blocks, and the coefficient extraction factors over the blocks (\cref{prop:blocks}). This gives
$\cA(t)=(1-I(t))^{-1}$ with $I_h$ divisible by $p^{h-1}$. On the other hand, the trace of the $r$-th power of
the Cartier matrix on the interior of a dilated polytope is an average over Teichm\"uller points, hence a
point count (\cref{prop:trace}). In that trace the digit positions sit on a circle rather than on a segment.
A configuration that covers the whole circle is divisible by $p^r$; any other can be cut open at an uncovered
gap, and a rescaling of exponents that changes neither divisibility by $p^r-1$ nor membership in the interior
(\cref{lem:rescale}) identifies it with a product of linear blocks, closed up by a trace
(\cref{prop:circular}). Counting configurations with a marked uncovered gap produces the logarithmic
derivative. \Cref{thm:C,thm:D} are then deduced from a comparison principle for $p$-adic power series
(\cref{prop:comparison}): two series whose logarithmic derivatives agree modulo $p^r$ in degree $r$ have the same
zeros in the disc $|t|<p$, and their quotient is a unit of $\Zp[[pt]]$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.95cm,y=-1.75cm,>={Stealth[length=1.9mm]},
 cell/.style={draw,rounded corners=2pt,align=center,text width=40mm,
 minimum height=11mm,inner sep=3pt,font=\scriptsize},
 ext/.style={cell,draw=citeblue,dashed},major/.style={cell,very thick,fill=black!5}]
\node[cell] (n0) at (0,0) {Twisted blocks\\\cref{eq:twistedinverse}};
\node[cell] (n1) at (1,0) {Moving supports\\\cref{eq:kummer-support}};
\node[ext] (n2) at (2,0) {Trace formula\\\cite{KummerTrace}};
\node[major] (n3) at (0,1) {Finite fields\\\cref{thm:F}};
\node[cell] (n4) at (1,1) {Circular labels\\\cref{eq:kummer-marked}};
\node[cell] (n5) at (2,1) {Rationality\\\cref{sec:kummer}};
\node[cell] (n6) at (0,2) {Shifted inverse\\\cref{eq:kummerinverse}};
\node[major] (n7) at (1,2) {Character orbits\\\cref{thm:kummer}};
\node[major] (n8) at (2,2) {Period transfers\\\cref{thm:threeperiod}};
\draw[->] (n0) -- (n3);
\draw[->] (n1) -- (n4);
\draw[->] (n2) -- (n5);
\draw[->] (n3) -- (n6);
\draw[->] (n4) -- (n7);
\draw[->] (n5) -- (n7);
\draw[->] (n6) -- (n7);
\draw[->] (n7) -- (n8);
\end{tikzpicture}
\caption{Twists, moving supports and the transfer to periods. The dashed box is external. The comparison principle also enters both slope calculations.}
\end{figure}
\section{Digits, Frobenius defects and linear blocks}\label{sec:linear}

The two situations of \cref{thm:A,thm:B} are treated together by means of a ``digit system''. The section
proves the product formula for the generating series and the divisibility~\eqref{eq:Ih}, which is part~(1) of
\cref{thm:C}.

\subsection{Digit systems}\label{ss:digits}
A digit system packages the polynomial attached to one base-$p$ digit. Throughout \cref{sec:linear}, $\Delta$
is a lattice polytope of dimension $n$ in $\RR^n$ with $J=\inter(\Delta)\cap\ZZ^n$ nonempty and $g=\#J$.

\begin{definition}\label{def:digit}
A \emph{digit system} on $\Delta$ is a finite family $\cD$ of Laurent polynomials $D\in\Zp[x^{\pm1}]$ with
$\supp(D)\subset(p-1)\Delta$. Its \emph{products} and \emph{matrices} are
\begin{equation}\label{eq:Gs}
 G_s(x)=\prod_{i=0}^{s-1}\Bigl(\sum_{D\in\cD}D(x)^{p^i}\Bigr),\qquad
 \gamma_s=\bigl([x^{p^su-v}]G_s\bigr)_{u,v\in J}\in\Mg(\Zp)\qquad(s\ge0),
\end{equation}
with $G_0=1$, so that $\gamma_0$ is the identity matrix; and $\Gamma(t)=\sum_{s\ge0}\gamma_st^s$.
\end{definition}

\begin{example}\label{ex:digits}
(A) Let $f$ satisfy~\eqref{eq:standing} and $\cD_f=\{f^{p-1}\}$. Since $(p-1)(1+p+\dots+p^{s-1})=p^s-1$,
\[
 G_s=\prod_{i=0}^{s-1}f^{(p-1)p^i}=f^{\,p^s-1},\qquad \gamma_s=\alpha_s,\qquad\Gamma=\cA .
\]
(B) Let $\Lambda$ be as in \cref{thm:B} and $\cD_\Lambda=\{\Lambda^d:\ 0\le d\le p-1\}$. As $0\in\Delta$, one has
$\supp(\Lambda^d)\subset d\Delta\subset(p-1)\Delta$. Every integer $0\le k<p^s$ has a unique expansion
$k=\sum_{i<s}d_ip^i$ with digits $0\le d_i\le p-1$, hence
\[
 G_s=\prod_{i=0}^{s-1}\ \sum_{d=0}^{p-1}\Lambda^{dp^i}=\sum_{k=0}^{p^s-1}\Lambda^k,\qquad\gamma_s=\varphi_s,\qquad\Gamma=\Phi .
\]
\end{example}

\subsection{Frobenius defects}\label{ss:defects}
The basic congruence $D(x)^p\equiv D(x^p)$ modulo $p$ is refined into a telescoping identity whose terms are
divisible by increasing powers of $p$.

\begin{definition}\label{def:Ra}
For $D\in\Zp[x^{\pm1}]$ put $R_0(D)=D$ and, for $a\ge1$,
\begin{equation}\label{eq:Ra}
 R_a(D)(x)=D(x)^{p^a}-D(x^p)^{p^{a-1}} .
\end{equation}
\end{definition}

\begin{lemma}\label{lem:Ra}
Let $D\in\Zp[x^{\pm1}]$ with $\supp(D)\subset(p-1)\Delta$. For every $a\ge0$,
\[
 R_a(D)\in p^a\,\Zp[x^{\pm1}]\qquad\text{and}\qquad\supp R_a(D)\subset(p-1)p^a\Delta .
\]
\end{lemma}
\begin{proof}
The case $a=0$ is the hypothesis. Let $a=1$ and write $D=\sum_wd_wx^w$. By the multinomial theorem every mixed
term of $D(x)^p$ has a coefficient divisible by $p$, so
\[
 D(x)^p\equiv\sum_wd_w^{\,p}x^{pw}\equiv\sum_wd_wx^{pw}=D(x^p)\pmod p,
\]
because $d^p\equiv d$ modulo $p$ for $d\in\Zp$. Next, if $U\equiv V$ modulo $p^a$ with $a\ge1$, say $U=V+p^aC$, then
\[
 U^p=V^p+\sum_{j=1}^{p}\binom pj V^{p-j}p^{aj}C^j\equiv V^p\pmod{p^{a+1}},
\]
since $p\mid\binom pj$ for $0<j<p$ and $ap\ge a+1$. Applying this $a-1$ times to $U=D(x)^p$, $V=D(x^p)$ gives
$D(x)^{p^a}\equiv D(x^p)^{p^{a-1}}$ modulo $p^a$. For the supports, $\supp D(x)^{p^a}\subset p^a(p-1)\Delta$, and
$D(x^p)$ has support in $p(p-1)\Delta$, so $\supp D(x^p)^{p^{a-1}}\subset p^{a-1}\cdot p(p-1)\Delta$.
\end{proof}

\begin{lemma}[Telescoping]\label{lem:telescope}
For $D\in\Zp[x^{\pm1}]$ and $i\ge0$,
\begin{equation}\label{eq:telescope}
 D(x)^{p^i}=\sum_{a=0}^{i}R_a(D)\bigl(x^{p^{\,i-a}}\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Put $t_a=D\bigl(x^{p^{i-a}}\bigr)^{p^a}$ for $0\le a\le i$. By~\eqref{eq:Ra}, with $x$ replaced by $x^{p^{i-a}}$,
\[
 R_a(D)\bigl(x^{p^{i-a}}\bigr)=D\bigl(x^{p^{i-a}}\bigr)^{p^a}-D\bigl(x^{p^{i-a+1}}\bigr)^{p^{a-1}}=t_a-t_{a-1}\qquad(1\le a\le i),
\]
and $R_0(D)(x^{p^i})=t_0$. The sum telescopes to $t_i=D(x)^{p^i}$.
\end{proof}

\subsection{Configurations and blocks}\label{ss:blocks}
Substituting~\eqref{eq:telescope} in~\eqref{eq:Gs} writes $G_s$ as a sum over choices of a digit and a defect
index at each position. The choices are organised by the gaps they cover.

\begin{definition}\label{def:config}
A \emph{configuration of length $s\ge1$} is a sequence $c=(D_i,a_i)_{0\le i<s}$ with $D_i\in\cD$ and integers
$0\le a_i\le i$. Its \emph{weight} and its \emph{polynomial} are
\[
 |c|=\sum_{i=0}^{s-1}a_i,\qquad Q_c(x)=\prod_{i=0}^{s-1}R_{a_i}(D_i)\bigl(x^{p^{\,i-a_i}}\bigr).
\]
For $1\le j\le s-1$ the \emph{gap} $j$ (between the positions $j-1$ and $j$) is \emph{covered} by the position $i$ if
$i-a_i<j\le i$; thus position $i$ covers the $a_i$ gaps immediately before it. The configuration is
\emph{connected} if every gap $1,\dots,s-1$ is covered by some position.
\end{definition}

By \cref{lem:telescope} and distributivity,
\begin{equation}\label{eq:Gsum}
 G_s=\prod_{i=0}^{s-1}\ \sum_{D\in\cD}\ \sum_{a=0}^{i}R_a(D)\bigl(x^{p^{i-a}}\bigr)=\sum_{c}Q_c ,
\end{equation}
the sum being over all configurations of length $s$.

\begin{lemma}\label{lem:config}
Let $c$ be a configuration of length $s$.
\begin{enumerate}
\item $Q_c\in p^{|c|}\Zp[x^{\pm1}]$ and $\supp Q_c\subset(p^s-1)\Delta$.
\item If $c$ is connected then $|c|\ge s-1$.
\item Let $0=\sigma_1<\sigma_2<\dots<\sigma_k<s$ be $0$ together with the uncovered gaps of $c$, and
 $h_b=\sigma_{b+1}-\sigma_b$ with $\sigma_{k+1}=s$. Then $c^{(b)}=(D_{\sigma_b+i},a_{\sigma_b+i})_{0\le i<h_b}$ is a
 connected configuration of length $h_b$ for each $b$, and
 \begin{equation}\label{eq:Qfactor}
  Q_c(x)=\prod_{b=1}^{k}Q_{c^{(b)}}\bigl(x^{p^{\sigma_b}}\bigr).
 \end{equation}
 Conversely, every sequence of connected configurations of lengths $h_1,\dots,h_k$ with $h_1+\dots+h_k=s$ arises
 in this way from exactly one configuration $c$ of length $s$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By \cref{lem:Ra} the factor $R_{a_i}(D_i)(x^{p^{i-a_i}})$ has coefficients in $p^{a_i}\Zp$ and support in
$p^{i-a_i}(p-1)p^{a_i}\Delta=(p-1)p^i\Delta$. The product has coefficients in $p^{|c|}\Zp$ and support in
$\sum_{i<s}(p-1)p^i\Delta=(p^s-1)\Delta$.

(2) Each of the $s-1$ gaps is covered by at least one position, and position $i$ covers exactly $a_i$ gaps. Hence
$\sum_ia_i\ge s-1$.

(3) Let $j=\sigma_b$ with $b\ge2$ be an uncovered gap and $i\ge j$ a position. Since $i$ does not cover $j$ and
$j\le i$, the condition $i-a_i<j$ fails, so $a_i\le i-j$. Thus, for $\sigma_b\le i<\sigma_{b+1}$, the index
$a_i$ satisfies $0\le a_i\le i-\sigma_b$, which is the condition for $c^{(b)}$ to be a configuration. A gap of
$c^{(b)}$ corresponds to a gap $j'$ of $c$ with $\sigma_b<j'<\sigma_{b+1}$; it is covered in $c$ by a position
$i\ge j'$ with $i-a_i<j'$; if $i\ge\sigma_{b+1}$ then $a_i\le i-\sigma_{b+1}$ gives $i-a_i\ge\sigma_{b+1}>j'$, a
contradiction, so $i$ is a position of the block $b$ and $c^{(b)}$ is connected. For~\eqref{eq:Qfactor} write
$i=\sigma_b+i'$:
\[
 R_{a_i}(D_i)\bigl(x^{p^{i-a_i}}\bigr)=R_{a_i}(D_i)\bigl((x^{p^{\sigma_b}})^{p^{\,i'-a_i}}\bigr).
\]
For the converse, concatenating connected configurations gives a configuration (the bound $a_i\le i-\sigma_b\le i$
holds), whose uncovered gaps are exactly $\sigma_2,\dots,\sigma_k$: these are not covered because a position of
block $b'\ge b$ reaches back at most to $\sigma_{b'}\ge\sigma_b$, and all other gaps are covered inside their block.
\end{proof}

\subsection{The block matrices}\label{ss:blockmatrices}
The coefficient extraction $[x^{p^su-v}]$ is compatible with the factorisation~\eqref{eq:Qfactor}; this is the
only place where interior points enter.

\begin{lemma}[Interior shift]\label{lem:shift}
Let $h\ge1$, $e\in(p^h-1)\Delta\cap\ZZ^n$ and $v\in J$. If $e+v\in p^h\ZZ^n$ then $(e+v)/p^h\in J$.
\end{lemma}
\begin{proof}
The point
\[
 \frac{e+v}{p^h}=\frac{p^h-1}{p^h}\cdot\frac{e}{p^h-1}+\frac1{p^h}\cdot v
\]
is a convex combination, with positive weights, of a point of $\Delta$ and a point of $\inter(\Delta)$; it is
therefore an interior point of $\Delta$, and it is a lattice point by hypothesis.
\end{proof}

\begin{definition}\label{def:Ih}
For $h\ge1$ let $I_h\in\Mg(\Zp)$ be the matrix with entries
\[
 (I_h)_{u,v}=\sum_{c\ \mathrm{connected\ of\ length}\ h}[x^{p^hu-v}]\,Q_c\qquad(u,v\in J),
\]
and $I(t)=\sum_{h\ge1}I_ht^h$.
\end{definition}

\begin{proposition}[Linear blocks]\label{prop:blocks}
For every $s\ge1$,
\begin{equation}\label{eq:blocks}
 \gamma_s=\sum_{k\ge1}\ \sum_{\substack{h_1,\dots,h_k\ge1\\ h_1+\dots+h_k=s}}I_{h_k}I_{h_{k-1}}\cdots I_{h_1}.
\end{equation}
\end{proposition}
\begin{proof}
By~\eqref{eq:Gsum} and \cref{lem:config}(3),
\[
 (\gamma_s)_{u,v}=\sum_{k\ge1}\ \sum_{h_1+\dots+h_k=s}\ \sum_{c^{(1)},\dots,c^{(k)}}
 [x^{p^su-v}]\prod_{b=1}^kQ_{c^{(b)}}\bigl(x^{p^{\sigma_b}}\bigr),
\]
where $c^{(b)}$ runs over the connected configurations of length $h_b$ and $\sigma_b=h_1+\dots+h_{b-1}$. Fix the
$c^{(b)}$. The coefficient on the right is the sum of $\prod_b[x^{e_b}]Q_{c^{(b)}}$ over all
$(e_1,\dots,e_k)$ with $e_b\in\supp Q_{c^{(b)}}$ and
\begin{equation}\label{eq:esum}
 \sum_{b=1}^kp^{\sigma_b}e_b=p^su-v .
\end{equation}
We claim that the solutions of~\eqref{eq:esum} are exactly the tuples
\[
 e_b=p^{h_b}u_b-u_{b-1}\quad(1\le b\le k),\qquad u_0=v,\quad u_k=u,\quad u_1,\dots,u_{k-1}\in J .
\]
Such tuples solve~\eqref{eq:esum}, because the sum telescopes:
$\sum_bp^{\sigma_b}(p^{h_b}u_b-u_{b-1})=\sum_b(p^{\sigma_{b+1}}u_b-p^{\sigma_b}u_{b-1})=p^su-v$.
Conversely let $(e_b)$ solve~\eqref{eq:esum}. If $k=1$ there is nothing to prove. If $k\ge2$, all terms
of~\eqref{eq:esum} with $b\ge2$, and $p^su$, are divisible by $p^{h_1}$, so $e_1+v\in p^{h_1}\ZZ^n$. As
$e_1\in(p^{h_1}-1)\Delta$ by \cref{lem:config}(1), \cref{lem:shift} gives $u_1:=(e_1+v)/p^{h_1}\in J$.
Subtracting $e_1$ and dividing by $p^{h_1}$,
\[
 \sum_{b=2}^kp^{\sigma_b-h_1}e_b=p^{s-h_1}u-u_1,
\]
which is an equation of the same form with $k-1$ blocks, and the claim follows by induction on $k$. Therefore
\[
 [x^{p^su-v}]\prod_bQ_{c^{(b)}}\bigl(x^{p^{\sigma_b}}\bigr)
 =\sum_{u_1,\dots,u_{k-1}\in J}\ \prod_{b=1}^k[x^{p^{h_b}u_b-u_{b-1}}]Q_{c^{(b)}} .
\]
Summing over the $c^{(b)}$ and using \cref{def:Ih} gives
\[
 \sum_{u_1,\dots,u_{k-1}\in J}\ \prod_{b=1}^k(I_{h_b})_{u_b,u_{b-1}}=(I_{h_k}\cdots I_{h_1})_{u,v}. \qedhere
\]
\end{proof}

\begin{corollary}\label{cor:inverse}
In $\Mg(\Zp[[t]])$ one has $\Gamma(t)=(1-I(t))^{-1}$, and $I_h\in p^{\,h-1}\Mg(\Zp)$ for all $h\ge1$. In
particular $I_1=\gamma_1$ and $I_2=\gamma_2-\gamma_1^2$.
\end{corollary}
\begin{proof}
Multiplying~\eqref{eq:blocks} by $t^s$ and summing over $s\ge1$, the right side becomes
\[
 \sum_{k\ge1}\ \sum_{h_1,\dots,h_k\ge1}I_{h_k}t^{h_k}\cdots I_{h_1}t^{h_1}=\sum_{k\ge1}I(t)^k .
\]
Adding $\gamma_0=1$ gives $\Gamma(t)=\sum_{k\ge0}I(t)^k=(1-I(t))^{-1}$. By \cref{lem:config}(1),(2), every term of \cref{def:Ih} lies in
$p^{h-1}\Zp$.
\end{proof}

This proves part~(1) of \cref{thm:C}: for $|t|<p$ one has $|I_ht^h|\le p\,(|t|/p)^h\to0$, so $I(t)$ and
$\det(1-I(t))$ converge on $\DD$.

\section{Cartier matrices on dilated polytopes and point counts}\label{sec:cartier}

The arithmetic side of \cref{thm:A} is the trace of a power of a finite matrix built from $f$. The section
computes this trace modulo $p^j$ as an alternating point count. Throughout, $f$ satisfies~\eqref{eq:standing}.

\subsection{The matrices}\label{ss:matrices}
The matrix below is the truncation, to the interior points of a dilate of $\Delta$, of the operator
``multiply by a power of $f$, then keep the exponents divisible by $p$''.

\begin{definition}\label{def:M}
For $j\ge1$ put $m=p^{\,j-1}$ and $J_m=\inter(m\Delta)\cap\ZZ^n$. The \emph{Cartier matrix of precision $j$} is
\[
 M^{(j)}=\bigl([x^{pu-v}]\,f^{(p-1)m}\bigr)_{u,v\in J_m},
\]
and for $r\ge1$ we put
\begin{equation}\label{eq:Ajr}
 A_{j,r}(x)=\prod_{i=0}^{r-1}f\bigl(x^{p^i}\bigr)^{(p-1)m},\qquad\supp A_{j,r}\subset m(p^r-1)\Delta .
\end{equation}
\end{definition}

The support statement holds because $(p-1)m(1+p+\dots+p^{r-1})=m(p^r-1)$. For $j=1$ and $g=1$ the matrix is the
scalar $\alpha_1$.

\begin{lemma}\label{lem:powers}
For $r\ge1$ and $u,v\in J_m$ one has $\bigl((M^{(j)})^r\bigr)_{u,v}=[x^{p^ru-v}]A_{j,r}$. Consequently, with
$q=p^r$,
\begin{equation}\label{eq:tracesum}
 \tr\bigl((M^{(j)})^r\bigr)=\sum_{u\in J_m}[x^{(q-1)u}]\,A_{j,r}.
\end{equation}
\end{lemma}
\begin{proof}
For $r=1$ this is the definition. Assume the statement for $r$. Since $A_{j,r+1}(x)=f(x)^{(p-1)m}A_{j,r}(x^p)$,
\[
 [x^{p^{r+1}u-v}]A_{j,r+1}=\sum_{e\in\ZZ^n}[x^{e}]A_{j,r}\cdot[x^{p^{r+1}u-v-pe}]f^{(p-1)m}.
\]
A nonzero term has $w:=p^{r+1}u-v-pe\in(p-1)m\Delta$. Then $pe=p^{r+1}u-v-w$ and $e':=p^ru-e$ satisfies
$pe'=v+w$, so that
\[
 e'=\frac{v+w}{p}=\frac1p\,v+\frac{p-1}{p}\cdot\frac{w}{p-1}\in\frac1p\inter(m\Delta)+\frac{p-1}{p}\,m\Delta\subset\inter(m\Delta),
\]
that is, $e'\in J_m$. Writing $e=p^ru-e'$ and using the induction hypothesis,
\[
 [x^{p^{r+1}u-v}]A_{j,r+1}=\sum_{e'\in J_m}[x^{p^ru-e'}]A_{j,r}\cdot[x^{pe'-v}]f^{(p-1)m}
 =\sum_{e'\in J_m}\bigl((M^{(j)})^r\bigr)_{u,e'}M^{(j)}_{e',v}.
\]
For~\eqref{eq:tracesum} take $u=v$ and sum.
\end{proof}

\subsection{Faces}\label{ss:faces}
The sum~\eqref{eq:tracesum} runs over interior points. It is expressed through sums over the lattice points of
the closed faces, which are averages over roots of unity.

\begin{lemma}[Face lemma]\label{lem:face}
Let $\tau$ be a nonempty face of a polytope $\Delta$, let $c_1,\dots,c_N>0$ and $y_1,\dots,y_N\in\Delta$. Then
$\sum_kc_ky_k\in(\sum_kc_k)\tau$ if and only if $y_k\in\tau$ for all $k$.
\end{lemma}
\begin{proof}
There are a linear form $\lambda$ and $\mu=\max_\Delta\lambda$ with $\tau=\{y\in\Delta:\lambda(y)=\mu\}$ (for
$\tau=\Delta$ take $\lambda=0$). The point $y=\sum_kc_ky_k/\sum_kc_k$ lies in $\Delta$, and
$\lambda(y)=\sum_kc_k\lambda(y_k)/\sum_kc_k\le\mu$ with equality exactly when $\lambda(y_k)=\mu$ for all $k$.
\end{proof}

Let $q=p^r$, let $\Qp(\mu_{q-1})$ be the unramified extension of $\Qp$ of degree $r$, with ring of integers
$\mathcal O_r$ and residue field $\Fq$, and let $\mu_{q-1}\subset\mathcal O_r^\times$ be the group of $(q-1)$-th roots
of unity; reduction modulo $p$ is a bijection $\mu_{q-1}\to\Fq^\times$~\cite[Ch.~II, \S4]{SerreLF}.

\begin{lemma}[Face sums]\label{lem:facesum}
For every nonempty face $\tau$ of $\Delta$,
\begin{equation}\label{eq:facesum}
 S_\tau:=\sum_{u\in m\tau\cap\ZZ^n}[x^{(q-1)u}]A_{j,r}=\frac1{(q-1)^n}\sum_{x\in\mu_{q-1}^n}\ \prod_{i=0}^{r-1}f_\tau\bigl(x^{p^i}\bigr)^{(p-1)m}.
\end{equation}
\end{lemma}
\begin{proof}
Put $P_\tau=\prod_{i<r}f_\tau(x^{p^i})^{(p-1)m}$. Expanding $A_{j,r}$, each term is obtained by choosing, in
each of the $N=(p-1)mr$ factors $f(x^{p^i})$, a monomial $f_wx^{p^iw}$ with $w\in\supp f\subset\Delta$; its
exponent is $\sum_kp^{i(k)}w_k$, and the weights add up to $\sum_kp^{i(k)}=(p-1)m(1+\dots+p^{r-1})=m(q-1)$. By
\cref{lem:face} the exponent lies in $m(q-1)\tau$ if and only if every chosen $w_k$ lies in $\tau$, that is,
if and only if the term is a term of $P_\tau$. Hence
\[
 [x^{(q-1)u}]A_{j,r}=[x^{(q-1)u}]P_\tau\quad(u\in m\tau),\qquad\supp P_\tau\subset m(q-1)\tau .
\]
The exponents of $P_\tau$ divisible by $q-1$ are therefore the $(q-1)u$ with $u\in m\tau\cap\ZZ^n$, and
$S_\tau=\sum_{e\in(q-1)\ZZ^n}[x^e]P_\tau$. Finally, for $e\in\ZZ^n$ the average of $x^e$ over $\mu_{q-1}^n$ is
$1$ if $e\in(q-1)\ZZ^n$ and $0$ otherwise.
\end{proof}

\begin{lemma}[Teichm\"uller points]\label{lem:teich}
Let $G\in\Zp[x^{\pm1}]$, $x\in\mu_{q-1}^n$ with reduction $\bar x\in(\Fq^\times)^n$, $j\ge1$ and $m=p^{j-1}$. Then
$\prod_{i=0}^{r-1}G(x^{p^i})\in\Zp$ and
\[
 \prod_{i=0}^{r-1}G\bigl(x^{p^i}\bigr)^{(p-1)m}\equiv\begin{cases}1&\text{if }\bar G(\bar x)\ne0,\\ 0&\text{if }\bar G(\bar x)=0\end{cases}\pmod{p^j}.
\]
\end{lemma}
\begin{proof}
The Frobenius automorphism $\sigma$ of $\Qp(\mu_{q-1})$ over $\Qp$ acts on $\mu_{q-1}$ by $\zeta\mapsto\zeta^p$. As
$G$ has coefficients in $\Zp$, $\sigma^i(G(x))=G(x^{p^i})$, so
$\nu:=\prod_{i<r}G(x^{p^i})=\mathrm N_{\Qp(\mu_{q-1})/\Qp}(G(x))\in\Zp$. It is a unit exactly when $G(x)$ is a unit
of $\mathcal O_r$, that is, when $\bar G(\bar x)\ne0$. If $\nu$ is a unit then $\nu^{(p-1)p^{j-1}}\equiv1$
modulo $p^j$, the group $(\ZZ/p^j)^\times$ having order $(p-1)p^{j-1}$. If $p\mid\nu$ then
$\vp(\nu^{(p-1)m})\ge(p-1)p^{j-1}\ge j$.
\end{proof}

\subsection{The trace as a point count}\label{ss:trace}
The interior of a polytope is recovered from its closed faces by the Euler relation; combining this with the
two preceding lemmas gives the trace.

\begin{lemma}[Euler relation]\label{lem:euler}
For every $y\in\Delta$,
\[
 \sum_{\tau\ni y}(-1)^{\dim\tau}=\begin{cases}(-1)^n&\text{if }y\in\inter(\Delta),\\ 0&\text{otherwise},\end{cases}
 \qquad\text{and}\qquad\sum_{\varnothing\ne\tau\le\Delta}(-1)^{\dim\tau}=1,
\]
the first sum being over the faces of $\Delta$ that contain $y$.
\end{lemma}
\begin{proof}
The second identity is the Euler--Poincar\'e formula $\sum_{i=0}^{n-1}(-1)^if_i=1-(-1)^n$ for the numbers $f_i$
of $i$-dimensional proper faces~\cite[Corollary~8.17]{Ziegler}, to which the term $(-1)^n$ of $\Delta$ is
added. For the first, let $\sigma$ be the face containing $y$ in its relative interior; the faces containing
$y$ are those containing $\sigma$. If $\sigma=\Delta$ the sum is $(-1)^n$. Otherwise the faces
$\tau\supseteq\sigma$ form an interval of the face lattice, which is the face lattice of a polytope $\Delta'$ of
dimension $d'=n-\dim\sigma-1\ge0$~\cite[Theorem~2.7]{Ziegler}, a face $\tau$ corresponding to a face of
dimension $\dim\tau-\dim\sigma-1$ of $\Delta'$, the empty face (of dimension $-1$) included. By the
Euler--Poincar\'e formula for $\Delta'$,
\[
 \sum_{\tau\supseteq\sigma}(-1)^{\dim\tau}=(-1)^{\dim\sigma+1}\Bigl(-1+\bigl(1-(-1)^{d'}\bigr)+(-1)^{d'}\Bigr)=0 .\qedhere
\]
\end{proof}

\begin{proposition}[Trace formula]\label{prop:trace}
Let $j\ge1$ and $r\ge j$. Then, with $q=p^r$,
\begin{equation}\label{eq:trace}
 \tr\bigl((M^{(j)})^r\bigr)\equiv(-1)^n-\sum_{\varnothing\ne\tau\le\Delta}(-1)^{\dim\tau}N_\tau(q)=\cN_r(f)\pmod{p^j}.
\end{equation}
\end{proposition}
\begin{proof}
By~\eqref{eq:tracesum} and the first identity of \cref{lem:euler} applied to $y=u/m$,
\[
 \tr\bigl((M^{(j)})^r\bigr)=(-1)^n\sum_{u\in m\Delta\cap\ZZ^n}\ \sum_{\tau\ni u/m}(-1)^{\dim\tau}[x^{(q-1)u}]A_{j,r}
 =(-1)^n\sum_{\tau}(-1)^{\dim\tau}S_\tau .
\]
By \cref{lem:facesum,lem:teich}, applied to $G=f_\tau$, and the bijection $\mu_{q-1}^n\to(\Fq^\times)^n$,
\[
 S_\tau\equiv\frac{\#\{\bar x\in(\Fq^\times)^n:\bar f_\tau(\bar x)\ne0\}}{(q-1)^n}=1-\frac{N_\tau(q)}{(q-1)^n}\pmod{p^j}.
\]
Since $r\ge j$ we have $q\equiv0$ and $(q-1)^n\equiv(-1)^n$ modulo $p^j$, so $S_\tau\equiv1-(-1)^nN_\tau(q)$ and
\[
 \tr\bigl((M^{(j)})^r\bigr)\equiv(-1)^n\sum_\tau(-1)^{\dim\tau}-\sum_\tau(-1)^{\dim\tau}N_\tau(q)\pmod{p^j}.
\]
The first sum equals $1$ by the second identity of \cref{lem:euler}.
\end{proof}

\begin{remark}[Toric interpretation]\label{rem:toric}
Assume that no $\bar f_\tau$ vanishes identically. Let $X_\Delta$ be the projective toric variety of $\Delta$ over
$\FF_p$; its torus orbits $O_\tau\cong\Gm^{\dim\tau}$ correspond to the nonempty faces, and the closure
$\overline Z_f$ of $\{\bar f=0\}$ meets $O_\tau$ in the zero set of $\bar f_\tau$, a function on $O_\tau$ up to a
monomial factor. The projection $(\Fq^\times)^n\to O_\tau(\Fq)$ is surjective with fibres of cardinality
$(q-1)^{n-\dim\tau}$, so $N_\tau(q)=(q-1)^{n-\dim\tau}\#(\overline Z_f\cap O_\tau)(\Fq)
\equiv(-1)^{n-\dim\tau}\#(\overline Z_f\cap O_\tau)(\Fq)$ modulo $q$, and
\[
 \cN_r(f)\equiv(-1)^n\bigl(1-\#\overline Z_f(\Fq)\bigr)\pmod q .
\]
Thus \cref{thm:A} is a congruence for the number of points of the compactified hypersurface. This remark is not
used in the proofs.
\end{remark}

\section{Circular blocks: proofs of Theorems A and B}\label{sec:circular}

The trace~\eqref{eq:tracesum} with $j=r$ involves the product of the $r$ twists of $f^{(p-1)p^{r-1}}$. The
positions of the twists are arranged on a circle; the section expands the trace over circular configurations
and identifies the result with the logarithmic derivative. As in \cref{sec:linear}, $\cD$ is a digit system on
$\Delta$.

\subsection{Circular configurations}\label{ss:circconf}
The definitions of \cref{def:config} are transported to the cyclic group $\ZZ/r$. Fix $r\ge1$ and put
\begin{equation}\label{eq:Psi}
 q=p^r,\qquad m=p^{\,r-1},\qquad\Psi_r(x)=\prod_{i=0}^{r-1}\Bigl(\sum_{D\in\cD}D\bigl(x^{p^i}\bigr)^{m}\Bigr),\qquad
 \mathcal T_r(\cD)=\sum_{u\in J_m}[x^{(q-1)u}]\,\Psi_r .
\end{equation}
For $\cD=\cD_f$ one has $\Psi_r=A_{r,r}$ and, by~\eqref{eq:tracesum}, $\mathcal T_r(\cD_f)=\tr\bigl((M^{(r)})^r\bigr)$.

By \cref{lem:telescope}, applied with exponent $p^{r-1}$ and with $x^{p^i}$ in place of $x$,
\begin{equation}\label{eq:circtelescope}
 D\bigl(x^{p^i}\bigr)^{m}=\sum_{a=0}^{r-1}R_a(D)\bigl(x^{p^{\,i+r-1-a}}\bigr)\qquad(0\le i\le r-1).
\end{equation}

\begin{definition}\label{def:circ}
A \emph{circular configuration} is a family $\kappa=(D_i,a_i)_{0\le i<r}$ with $D_i\in\cD$ and $0\le a_i\le r-1$. Its
weight is $|\kappa|=\sum_ia_i$ and its polynomial is
\[
 P_\kappa(x)=\prod_{i=0}^{r-1}R_{a_i}(D_i)\bigl(x^{p^{\,i+r-1-a_i}}\bigr),\qquad\text{so that}\qquad\Psi_r=\sum_\kappa P_\kappa
\]
by~\eqref{eq:circtelescope}. The factor $i$ is given the \emph{label} $e(i)=i-1\in\ZZ/r$. There are $r$ \emph{gaps}
$\gamma_e$, $e\in\ZZ/r$, the gap $\gamma_e$ lying between the labels $e-1$ and $e$; the factor with label $e$ and
index $a$ \emph{covers} the $a$ gaps $\gamma_e,\gamma_{e-1},\dots,\gamma_{e-a+1}$. If the gap $\gamma_c$ is not covered
by any factor, the \emph{linearisation of $\kappa$ at $c$} is the sequence
\[
 \lambda_c(\kappa)=\bigl(D^{(j)},a^{(j)}\bigr)_{0\le j<r},\qquad\bigl(D^{(j)},a^{(j)}\bigr)=\text{the pair }(D_i,a_i)\text{ of the factor with label }c+j .
\]
\end{definition}

\begin{lemma}\label{lem:linearise}
Let $\gamma_c$ be an uncovered gap of the circular configuration $\kappa$.
\begin{enumerate}
\item $\lambda_c(\kappa)$ is a configuration of length $r$ in the sense of \cref{def:config}, and its uncovered
 gaps $1\le j\le r-1$ correspond to the uncovered gaps $\gamma_{c+j}$ of $\kappa$ other than $\gamma_c$.
\item $\kappa\mapsto\lambda_c(\kappa)$ is a bijection from the circular configurations with $\gamma_c$ uncovered
 onto the configurations of length $r$.
\item If every gap of a circular configuration $\kappa$ is covered then $|\kappa|\ge r$ and
 $P_\kappa\in p^r\Zp[x^{\pm1}]$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The factor with label $c+j$, $0\le j\le r-1$, and index $a\le r-1$ covers the gaps $\gamma_{c+j'}$ with
$j'\in\{j,j-1,\dots,j-a+1\}$. These are $a\le r-1$ consecutive integers in the range $(-r,r)$, so one of them is
$\equiv0$ modulo $r$ if and only if $j-a+1\le0$. As $\gamma_c$ is uncovered, $a\le j$: this is the condition
$0\le a^{(j)}\le j$ of \cref{def:config}. Moreover all $j'$ then lie in $\{1,\dots,j\}$, and the factor covers
$\gamma_{c+j'}$ exactly when $j-a<j'\le j$, which is the rule of \cref{def:config} for the position $j$ and the gap
$j'$.

(2) The inverse map places a configuration $(D^{(j)},a^{(j)})_j$ on the circle, the position $j$ receiving the
label $c+j$; the bound $a^{(j)}\le j\le r-1$ makes it a circular configuration, and by the computation in~(1) the
gap $\gamma_c$ is uncovered.

(3) Each of the $r$ gaps is covered at least once and the factor $i$ covers $a_i$ gaps, so $\sum_ia_i\ge r$; the
divisibility follows from \cref{lem:Ra}.
\end{proof}

\subsection{Rescaling}\label{ss:rescale}
The polynomial $P_\kappa$ and the polynomial $Q_{\lambda_c(\kappa)}$ of the linearisation have the same factors,
evaluated at different powers of $x$. The next lemma shows that the functional $\mathcal T_r$ does not see
the difference.

\begin{lemma}[Rescaling]\label{lem:rescale}
Let $\kappa$ be a circular configuration with an uncovered gap $\gamma_c$. Then
\begin{equation}\label{eq:rescale}
 \sum_{u\in J_m}[x^{(q-1)u}]\,P_\kappa=\sum_{u\in J}[x^{(q-1)u}]\,Q_{\lambda_c(\kappa)} .
\end{equation}
\end{lemma}
\begin{proof}
Index the factors by the position $j\in\{0,\dots,r-1\}$ of the linearisation, and let $\hat e_j\in\{r-1,\dots,2r-2\}$
be the integer $i+r-1$ of the corresponding factor $i$; thus $\hat e_j\equiv c+j$ modulo $r$. Then
\[
 P_\kappa=\prod_{j}R_{a^{(j)}}(D^{(j)})\bigl(x^{p^{\hat e_j-a^{(j)}}}\bigr),\qquad
 Q_{\lambda_c(\kappa)}=\prod_{j}R_{a^{(j)}}(D^{(j)})\bigl(x^{p^{\,j-a^{(j)}}}\bigr).
\]
Both sides of~\eqref{eq:rescale} are sums of products $\prod_j\rho_j$ of coefficients $\rho_j=[x^{w_j}]R_{a^{(j)}}(D^{(j)})$
over families of exponents $(w_j)_j$, $w_j\in\supp R_{a^{(j)}}(D^{(j)})$, subject to the conditions
\[
 E:=\sum_jp^{\hat e_j-a^{(j)}}w_j\in(q-1)J_m\qquad\text{resp.}\qquad E':=\sum_jp^{\,j-a^{(j)}}w_j\in(q-1)J .
\]
It suffices to show that the two conditions are equivalent.

\emph{Divisibility.} Let $\tilde c\in\{0,\dots,r-1\}$ represent $c$. Since $p^r\equiv1$ modulo $q-1$ and
$\hat e_j\equiv\tilde c+j$ modulo $r$, we get $p^{\hat e_j-a^{(j)}}\equiv p^{\tilde c}\,p^{\,j-a^{(j)}}$ modulo $q-1$,
hence $E\equiv p^{\tilde c}E'$ modulo $(q-1)\ZZ^n$. As $p^{\tilde c}$ is invertible modulo $q-1$,
\[
 E\in(q-1)\ZZ^n\iff E'\in(q-1)\ZZ^n .
\]
\emph{Interior.} By \cref{lem:Ra}, $y_j:=w_j/((p-1)p^{a^{(j)}})\in\Delta$, and
\begin{gather*}
 E=\sum_j(p-1)p^{\hat e_j}\,y_j,\qquad E'=\sum_j(p-1)p^{\,j}\,y_j,\\
 \sum_j(p-1)p^{\hat e_j}=m(q-1),\qquad\sum_j(p-1)p^j=q-1 .
\end{gather*}
So $E\in m(q-1)\Delta$ and $E'\in(q-1)\Delta$. The boundary of a polytope is the union of its proper faces. By
\cref{lem:face}, $E$ lies in $m(q-1)\tau$ for a proper face $\tau$ if and only if all $y_j$ lie in $\tau$, if
and only if $E'$ lies in $(q-1)\tau$. Therefore
\[
 E\in\inter\bigl(m(q-1)\Delta\bigr)\iff E'\in\inter\bigl((q-1)\Delta\bigr).
\]
Since $(q-1)J_m=(q-1)\ZZ^n\cap\inter(m(q-1)\Delta)$ and $(q-1)J=(q-1)\ZZ^n\cap\inter((q-1)\Delta)$, the two
conditions are equivalent.
\end{proof}

\subsection{The circular expansion}\label{ss:expansion}
Summing over all circular configurations, and counting those with a marked uncovered gap, gives the
logarithmic derivative.

\begin{lemma}\label{lem:trlog}
Let $I(t)\in t\,\Mg(\Qp[[t]])$. Then $\tr\sum_{k\ge1}\frac1kI(t)^k=-\log\det(1-I(t))$ in $\Qp[[t]]$.
\end{lemma}
\begin{proof}
Both sides vanish at $t=0$. Cyclic invariance of trace gives the derivative of the left side as
\[
 \tr\sum_{k\ge1}\frac1k\sum_{l=0}^{k-1} I^lI'I^{k-1-l}
 =\tr\sum_{k\ge1}I^{k-1}I'=\tr\bigl((1-I)^{-1}I'\bigr).
\]
 The derivative of the right side is $\tr\bigl((1-I)^{-1}I'\bigr)$ by Jacobi's
formula $\frac{d}{dt}\det X=\det X\cdot\tr(X^{-1}X')$ applied to $X=1-I$.
\end{proof}

\begin{proposition}[Circular expansion]\label{prop:circular}
For every digit system $\cD$ on $\Delta$ and every $r\ge1$,
\begin{equation}\label{eq:circular}
 \mathcal T_r(\cD)\equiv[t^r]\,t\frac{d}{dt}\log\det\Gamma(t)\pmod{p^r}.
\end{equation}
\end{proposition}
\begin{proof}
For a circular configuration $\kappa$ put $\mathcal T(\kappa)=\sum_{u\in J_m}[x^{(q-1)u}]P_\kappa\in\Zp$, so that
$\mathcal T_r(\cD)=\sum_\kappa\mathcal T(\kappa)$. Let $K_k$ be the set of circular configurations with exactly
$k$ uncovered gaps and $S_k=\sum_{\kappa\in K_k}\mathcal T(\kappa)\in\Zp$. By \cref{lem:linearise}(3),
\begin{equation}\label{eq:S0}
 \mathcal T_r(\cD)=\sum_{k=0}^rS_k\equiv\sum_{k=1}^rS_k\pmod{p^r}.
\end{equation}
Fix $k\ge1$ and count the pairs $(\kappa,c)$ with $\kappa\in K_k$ and $\gamma_c$ an uncovered gap of $\kappa$; each
$\kappa$ occurs in exactly $k$ pairs, so
\[
 k\,S_k=\sum_{c\in\ZZ/r}\ \sum_{\substack{\kappa\in K_k\\ \gamma_c\ \mathrm{uncovered}}}\mathcal T(\kappa)
 =\sum_{c\in\ZZ/r}\ \sum_{\substack{\kappa\in K_k\\ \gamma_c\ \mathrm{uncovered}}}\ \sum_{u\in J}[x^{qu-u}]\,Q_{\lambda_c(\kappa)},
\]
by \cref{lem:rescale}. For fixed $c$, by \cref{lem:linearise}(1),(2), $\lambda_c$ maps the configurations in the
inner sum bijectively onto the configurations of length $r$ with exactly $k-1$ uncovered gaps, that is, by
\cref{lem:config}(3), onto the sequences of $k$ connected configurations of lengths $h_1,\dots,h_k$ with
$h_1+\dots+h_k=r$. For such a sequence the proof of \cref{prop:blocks}, with $s=r$ and $v=u$, gives
\[
 \sum_{c^{(1)},\dots,c^{(k)}}[x^{qu-u}]\prod_bQ_{c^{(b)}}\bigl(x^{p^{\sigma_b}}\bigr)=(I_{h_k}\cdots I_{h_1})_{u,u}.
\]
Summing over $u\in J$, over the compositions, and over the $r$ values of $c$,
\[
 k\,S_k=r\sum_{h_1+\dots+h_k=r}\tr(I_{h_k}\cdots I_{h_1})=r\,[t^r]\tr\bigl(I(t)^k\bigr).
\]
Hence, in $\Qp$ and then in $\Zp$, by~\eqref{eq:S0}, \cref{lem:trlog} and \cref{cor:inverse},
\[
 \mathcal T_r(\cD)\equiv\sum_{k=1}^{r}\frac rk[t^r]\tr\bigl(I(t)^k\bigr)=r\,[t^r]\bigl(-\log\det(1-I(t))\bigr)
 =[t^r]\,t\frac{d}{dt}\log\det\Gamma(t)\pmod{p^r};
\]
the sum may be extended to all $k\ge1$ because $[t^r]I(t)^k=0$ for $k>r$. No division by $k$ takes place in the
congruence itself: each $S_k$ is an element of $\Zp$, equal to $\frac rk[t^r]\tr(I(t)^k)$.
\end{proof}

\subsection{Proof of Theorem A}\label{ss:proofA}
The theorem is the combination of the two computations of the same trace.

\begin{proof}[Proof of \cref{thm:A}]
Take $\cD=\cD_f$ (\cref{ex:digits}(A)), so that $\Gamma=\cA$ and $\mathcal T_r(\cD_f)=\tr((M^{(r)})^r)$. By
\cref{prop:circular} this trace is congruent to $b_r(f)$ modulo $p^r$, and by \cref{prop:trace} with $j=r$ it is
congruent to $\cN_r(f)$ modulo $p^r$.
\end{proof}

\subsection{Proof of Theorem B}\label{ss:proofB}
For the digit system of the truncated sums the functional $\mathcal T_r$ is compared with that of $f=1-\Lambda$
face by face. Let $\Lambda$ be as in \cref{thm:B} and $f=1-\Lambda$. The origin is an interior point of
$\Delta(\Lambda)$, hence not a vertex, so $\Delta(f)=\Delta(\Lambda)=\Delta$ whatever the constant term of
$\Lambda$.

\begin{lemma}[Digit sums]\label{lem:digitsum}
Let $x\in\mu_{q-1}^n$ and $y_i=\Lambda(x^{p^i})^m\in\mathcal O_r$, $m=p^{r-1}$. Then
\[
 \prod_{i=0}^{r-1}\ \sum_{d=0}^{p-1}y_i^{\,d}\equiv\begin{cases}1&\text{if }\bar\Lambda(\bar x)\ne1,\\ 0&\text{if }\bar\Lambda(\bar x)=1\end{cases}\pmod{p^r\mathcal O_r}.
\]
\end{lemma}
\begin{proof}
Let $\sigma$ be the Frobenius automorphism. Then $\Lambda(x^{p^{i+1}})=\sigma(\Lambda(x^{p^i}))\equiv\Lambda(x^{p^i})^p$
modulo $p\mathcal O_r$, and raising to the power $m=p^{r-1}$ as in the proof of \cref{lem:Ra} gives
$y_{i+1}\equiv y_i^{\,p}$ modulo $p^r\mathcal O_r$; also $y_r=y_0$ because $x^q=x$. The residue of $y_i$ is
$\bar\Lambda(\bar x)^{p^{i+r-1}}$, which equals $1$ if and only if $\bar\Lambda(\bar x)=1$.

If $\bar\Lambda(\bar x)\ne1$, every $y_i-1$ is a unit and
$\sum_{d<p}y_i^d=(y_i^p-1)/(y_i-1)\equiv(y_{i+1}-1)/(y_i-1)$ modulo $p^r\mathcal O_r$; the product over
$0\le i\le r-1$ telescopes to $(y_r-1)/(y_0-1)=1$. If $\bar\Lambda(\bar x)=1$, every $y_i\equiv1$ modulo
$p\mathcal O_r$, so each of the $r$ sums is $\equiv p\equiv0$ modulo $p\mathcal O_r$ and the product vanishes
modulo $p^r\mathcal O_r$.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}]
Let $\Psi^\Lambda_r$ and $\Psi^f_r$ be the polynomials~\eqref{eq:Psi} of the digit systems $\cD_\Lambda$ and
$\cD_f$; both have support in $m(q-1)\Delta$. For a nonempty face $\tau$ put
$S^\bullet_\tau=\sum_{u\in m\tau\cap\ZZ^n}[x^{(q-1)u}]\Psi^\bullet_r$. As in the proof of \cref{prop:trace},
\cref{lem:euler} gives $\mathcal T_r(\cD_\bullet)=(-1)^n\sum_\tau(-1)^{\dim\tau}S^\bullet_\tau$ in both cases.

\emph{The face $\tau=\Delta$.} Here $S^\bullet_\Delta$ is the average of $\Psi^\bullet_r$ over $\mu_{q-1}^n$. By
\cref{lem:digitsum}, $\Psi^\Lambda_r(x)\equiv1$ or $0$ modulo $p^r$ according as $\bar\Lambda(\bar x)\ne1$ or
$=1$; by \cref{lem:teich} with $G=f$ and $j=r$ the same holds for $\Psi^f_r(x)$. Hence
$S^\Lambda_\Delta\equiv S^f_\Delta$ modulo $p^r$.

\emph{Proper faces.} Expand $\Psi^\Lambda_r=\sum_{(d_i)}\prod_i\Lambda(x^{p^i})^{d_im}$ over digit vectors
$(d_i)\in\{0,\dots,p-1\}^r$. The term of $(d_i)$ is a sum of monomials with exponents in $c\,\Delta$,
$c=m\sum_id_ip^i\le m(q-1)$, with equality only for $d_i=p-1$ for all $i$. As the origin is interior to
$\Delta$, $c\Delta\subset\inter(m(q-1)\Delta)$ whenever $c<m(q-1)$. So the monomials of $\Psi^\Lambda_r$ on the
boundary of $m(q-1)\Delta$ are those of $\prod_i\Lambda(x^{p^i})^{(p-1)m}$. In the same way, expanding
$\Psi^f_r=\prod_i(1-\Lambda(x^{p^i}))^{(p-1)m}$ by the binomial theorem, the monomials on the boundary are those
of $\prod_i(-\Lambda(x^{p^i}))^{(p-1)m}$. The sign disappears since $(p-1)m$ is even except when
$p=2$ and $r=1$, in which case both signs agree modulo $2$. Therefore
$S^\Lambda_\tau\equiv S^f_\tau\pmod{p^r}$ for every proper face $\tau$.

Consequently $\mathcal T_r(\cD_\Lambda)\equiv\mathcal T_r(\cD_f)\equiv\cN_r(f)$ modulo $p^r$, the second
congruence by \cref{prop:trace}. \Cref{prop:circular} for $\cD_\Lambda$, whose series is $\Gamma=\Phi$, gives~\eqref{eq:thmB}.
If $J=\{0\}$ then $\varphi_s=F_s$, and $B_s=\CT(f^{p^s-1})$ is the matrix $\alpha_s$ of $f$, to which
\cref{thm:A} applies.
\end{proof}

\section{Zeros in the disc: proofs of Theorems C and D}\label{sec:slopes}

A congruence modulo $p^r$ in degree $r$ between two logarithmic derivatives forces the two functions to have
the same zeros in the disc $|t|<p$. This comparison principle is proved first; the two theorems follow.

\subsection{Analytic functions on the open disc}\label{ss:analytic}
The facts recalled here are standard~\cite[Ch.~IV]{Koblitz}. Let $\DD=\{t\in\Cp:|t|<p\}$ and let
$\mathcal O(\DD)$ be the ring of power series $h=\sum_jh_jt^j\in\Cp[[t]]$ with $|h_j|\rho^j\to0$ for every
$\rho<p$. Such a series converges on $\DD$; around any $t_0\in\DD$ it has an expansion
$h=\sum_kh_k^{(t_0)}(t-t_0)^k$ converging on $\DD$, and $\ord_{t_0}h$ denotes the least $k$ with
$h^{(t_0)}_k\ne0$ (for $h\ne0$). Orders add under products, and $\ord_{t_0}h'=\ord_{t_0}h-1$ when
$\ord_{t_0}h\ge1$. For $\rho<p$ in the value group of $\Cp$, a nonzero $h\in\mathcal O(\DD)$ has finitely many
zeros in the closed disc $|t|\le\rho$, and their number, counted with multiplicity, is
\begin{equation}\label{eq:zerocount}
 \#\{\text{zeros of }h\text{ in }|t|\le\rho\}=\max\bigl\{j:\ |h_j|\rho^j=\max_i|h_i|\rho^i\bigr\}.
\end{equation}

\begin{lemma}\label{lem:division}
Let $h\in\mathcal O(\DD)$ and $t_0\in\DD\smallsetminus\{0\}$ with $h(t_0)=0$. Then $h/(1-t/t_0)\in\mathcal O(\DD)$.
\end{lemma}
\begin{proof}
The coefficients of $g=h\cdot\sum_{l\ge0}(t/t_0)^l$ are $g_n=\sum_{k\le n}h_kt_0^{k-n}=-\sum_{k>n}h_kt_0^{k-n}$, the
second equality because $\sum_kh_kt_0^k=0$. For $\rho<p$ put $\rho'=\max(\rho,|t_0|)<p$. Then
$|g_n|\rho^n\le\max_{k>n}|h_k||t_0|^{k-n}\rho^n\le\max_{k>n}|h_k|\rho'^{\,k}\to0$.
\end{proof}

\begin{lemma}\label{lem:orders}
Let $N,D,E\in\mathcal O(\DD)$ with $N,D\neq0$ and $t\,(N'D-ND')=E\,N\,D$. Then $\ord_{t_0}N=\ord_{t_0}D$ for
every $t_0\in\DD\smallsetminus\{0\}$.
\end{lemma}
\begin{proof}
Let $a=\ord_{t_0}N$, $b=\ord_{t_0}D$ and write $N=(t-t_0)^aN_1$, $D=(t-t_0)^bD_1$ with $N_1(t_0)D_1(t_0)\ne0$. Then
\[
 N'D-ND'=(t-t_0)^{a+b-1}\Bigl((a-b)N_1D_1+(t-t_0)(N_1'D_1-N_1D_1')\Bigr).
\]
If $a\ne b$, the left side of the hypothesis has order exactly $a+b-1$ at $t_0$, because $t_0\ne0$ and
$(a-b)N_1(t_0)D_1(t_0)\ne0$, whereas the right side has order at least $a+b$.
\end{proof}

\begin{lemma}\label{lem:zerofree}
Let $U=\sum_jU_jt^j\in\mathcal O(\DD)$ with $U_0=1$ and without zeros in $\DD$. Then $|U_j|\le p^{-j}$ for all $j$.
\end{lemma}
\begin{proof}
For $\rho<p$ in the value group, $U$ has no zero in $|t|\le\rho$, so by~\eqref{eq:zerocount} the maximum of
$|U_i|\rho^i$ is attained only at $i=0$: $|U_j|\rho^j<1$ for $j\ge1$. Let $\rho\to p$.
\end{proof}

\subsection{The comparison principle}\label{ss:comparison}
The principle is stated for an arbitrary family of numbers playing the role of Frobenius eigenvalues, so that
it applies both to Dwork's eigenvalues and to those of a cohomological factor.

\begin{proposition}[Comparison principle]\label{prop:comparison}
Let $S\in(1+t\Zp[[t]])\cap\mathcal O(\DD)$ and define $\beta_r\in\Zp$ by $-t\frac{d}{dt}\log S=\sum_{r\ge1}\beta_rt^r$.
Let $(\omega_i,\varepsilon_i)_{i\in\Xi}$ be a finite family with $\omega_i\in\Cp$, $0<|\omega_i|\le1$,
$\varepsilon_i\in\{\pm1\}$, such that
\begin{equation}\label{eq:comphyp}
 R(t):=\prod_{i\in\Xi}(1-\omega_it)^{\varepsilon_i}\in\Qp(t)\qquad\text{and}\qquad
 \beta_r\equiv\sum_{i\in\Xi}\varepsilon_i\omega_i^{\,r}\pmod{p^r\mathcal O_{\Cp}}\quad\text{for all }r\ge1 .
\end{equation}
Let $\Xi_<=\{i\in\Xi:\vp(\omega_i)<1\}$ and $R_<(t)=\prod_{i\in\Xi_<}(1-\omega_it)^{\varepsilon_i}$. Then:
\begin{enumerate}
\item $R_<$ is a polynomial, $R_<\in1+t\Zp[t]$;
\item the zeros of $S$ in $\DD$, counted with multiplicity, are exactly the zeros of $R_<$;
\item $S=R_<\cdot U$ with $U\in1+pt\,\Zp[[pt]]$, that is, $U=\sum_jU_jt^j$ with $U_0=1$ and $U_j\in p^j\Zp$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Step 1: rationality over $\Qp$.} After cancellation the zeros and poles of $R$
are algebraic over $\Qp$. Each irreducible factor over $\Qp$ has all its roots at the same absolute value. The divisor of $R_<$ is the part of the divisor of
$R$ supported in $\DD$ (cancellations in $R$ occur between equal $\omega_i$, which have equal valuations), so
$R_<$ and $R_\ge:=R/R_<$, normalised to have constant coefficient one, lie in $\Qp(t)$. Their logarithmic derivatives
have coefficients in $\Qp$: with $\Xi_\ge=\Xi\smallsetminus\Xi_<$,
\[
 \sum_{i\in\Xi_<}\varepsilon_i\omega_i^r\in\Qp,\qquad\sum_{i\in\Xi_\ge}\varepsilon_i\omega_i^r\in\Qp\cap p^r\mathcal O_{\Cp}=p^r\Zp ,
\]
the last because $|\omega_i^r|\le p^{-r}$ for $i\in\Xi_\ge$. With~\eqref{eq:comphyp} it follows that
\begin{equation}\label{eq:deltar}
 \delta_r:=\beta_r-\sum_{i\in\Xi_<}\varepsilon_i\omega_i^r\in p^r\Zp\qquad(r\ge1).
\end{equation}
\emph{Step 2: orders.} Put
\[
 N=S\cdot\prod_{i\in\Xi_<,\ \varepsilon_i=-1}(1-\omega_it),\qquad D=\prod_{i\in\Xi_<,\ \varepsilon_i=+1}(1-\omega_it),\qquad
 E=-\sum_{r\ge1}\delta_rt^r .
\]
Then $N,D\in\mathcal O(\DD)$, and $E\in\mathcal O(\DD)$ by~\eqref{eq:deltar}. Since
$-t\frac{d}{dt}\log(1-\omega t)=\sum_{r\ge1}\omega^rt^r$, the formal series $N/D=S/R_<$ satisfies
$-t\frac{d}{dt}\log(N/D)=\sum_r\delta_rt^r$, that is, $t(N'D-ND')=E\,N\,D$ in $\Cp[[t]]$. By \cref{lem:orders},
$\ord_{t_0}N=\ord_{t_0}D$ for all $t_0\in\DD\smallsetminus\{0\}$. The zeros of $D$ and of the polynomial factor of
$N$ are the points $1/\omega_i$, $i\in\Xi_<$, which lie in $\DD\smallsetminus\{0\}$ because $1\le|1/\omega_i|<p$. Hence, for every
$t_0\in\DD\smallsetminus\{0\}$,
\[
 \ord_{t_0}S=\#\{i\in\Xi_<:\varepsilon_i=+1,\ \omega_i=1/t_0\}-\#\{i\in\Xi_<:\varepsilon_i=-1,\ \omega_i=1/t_0\}=\ord_{t_0}R_< .
\]
\emph{Step 3: conclusions.} As $\ord_{t_0}S\ge0$ and all zeros and poles of $R_<$ lie in $\DD\smallsetminus\{0\}$, the
rational function $R_<$ has no poles: it is a polynomial with $R_<(0)=1$, and~(2) holds ($S(0)=1$). Its
coefficients are elementary symmetric functions of numbers of absolute value at most one and lie in $\Qp$, hence
in $\Zp$; this is~(1). Finally $U:=S/R_<\in1+t\Zp[[t]]$; dividing successively by the linear factors of $R_<$
and using \cref{lem:division}, $U\in\mathcal O(\DD)$, and $U$ has no zeros in $\DD$ by~(2). By \cref{lem:zerofree},
$|U_j|\le p^{-j}$, so $U_j\in p^j\Zp$.
\end{proof}

\subsection{Proof of Theorem C}\label{ss:proofC}
The eigenvalues of the point counts are supplied by Dwork's theorem.

\begin{proof}[Proof of \cref{thm:C}]
Part~(1) is \cref{cor:inverse} for the digit systems of \cref{ex:digits}. For each nonempty face $\tau$,
$N_\tau(p^r)$ is the number of $\FF_{p^r}$-points of the affine variety $\{\bar f_\tau=0\}\subset\Gm^n$ over
$\FF_p$ (the whole torus if $\bar f_\tau=0$). By Dwork's theorem~\cite{DworkRat} its zeta function
$\exp(\sum_rN_\tau(p^r)t^r/r)$ is a rational function. Hence $Z_f(t)$ is rational,
$Z_f(t)^{-1}=\prod_{i}(1-\omega_it)^{\varepsilon_i}$ with $\omega_i\in\Qbar^\times$, and
$\cN_r(f)=\sum_i\varepsilon_i\omega_i^r$. Both $Z_f$ and $Z_f^{-1}$ lie in $1+t\ZZ[[t]]$, so they converge on the
open unit disc of $\Cp$ and neither has a zero or a pole there: $|\omega_i|\le1$ for every $i$.

Write $\Gamma=\cA$ in the power case and $\Gamma=\Phi$ in the sum case.
Apply \cref{prop:comparison} to $S=\det(1-I(t))=\det\Gamma(t)^{-1}$, which lies in $1+t\Zp[[t]]$ and in
$\mathcal O(\DD)$ by part~(1). Here $\beta_r=[t^r]\,t\frac{d}{dt}\log\det\Gamma(t)\equiv\cN_r(f)$ modulo $p^r$ by
\cref{thm:A} (resp.\ \cref{thm:B}), and $R=Z_f^{-1}\in\QQ(t)$, so~\eqref{eq:comphyp} holds and $R_<=Q_f$.
Parts~(1)--(3) of the proposition give that $Q_f$ is a polynomial in $1+t\Zp[t]$, that its zeros are the zeros
of $\det\Gamma(t)^{-1}$ in $\DD$, and that $\det\Gamma(t)\cdot Q_f(t)=U^{-1}\in1+pt\Zp[[pt]]$. The coefficient of
$t^s$ in $\det\Gamma(t)\cdot Q_f(t)$ is $\sum_i\pi_i\delta_{s-i}$, which is therefore divisible by $p^s$.
\end{proof}

\subsection{Proof of Theorem D}\label{ss:proofD}
With a single interior point, $S=1-I(t)$ is a scalar series whose coefficients are constrained
by~\eqref{eq:Ih}.

\begin{proof}[Proof of \cref{thm:D}]
(1) Let $0\le\lambda<1$ be rational and $\rho=p^\lambda$. The coefficients of $S=1-\sum_hI_ht^h$ satisfy
$|I_h|\rho^h=p^{-\phi_\lambda(h)}$ with $\phi_\lambda(h)=\vp(I_h)-\lambda h$, and $\phi_\lambda(0)=0$ for the
constant term. By~\eqref{eq:Ih},
\[
 \phi_\lambda(h)=(1-\lambda)h-1\ \text{ if }\vp(I_h)=h-1,\qquad\phi_\lambda(h)\ge(1-\lambda)h>0\ \text{ if }\vp(I_h)\ge h .
\]
Suppose $k<\infty$. The indices $h\ge1$ with $\vp(I_h)=h-1$ satisfy $h\ge k$, and $(1-\lambda)h-1$ increases
with $h$. If $\lambda<(k-1)/k$ then $(1-\lambda)h-1>h/k-1\ge0$ for these $h$, so the minimum of $\phi_\lambda$ is
$0$, attained only at the index $0$: by~\eqref{eq:zerocount}, $S$ has no zero with $|t|\le p^\lambda$. If
$(k-1)/k\le\lambda<1$ then $\phi_\lambda(k)=(1-\lambda)k-1\le0$ is the minimum, and $k$ is the largest index
attaining it: $S$ has exactly $k$ zeros with $|t|\le p^\lambda$. Hence $S$ has exactly $k$ zeros in $\DD$, all of
absolute value $p^{(k-1)/k}$. If $k=\infty$ then $\phi_\lambda(h)>0$ for all $h\ge1$ and $S$ has no zero in
$\DD$. By \cref{thm:C}(3) these zeros are the zeros of $Q_f$; so $\deg Q_f=k$ and its reciprocal roots have
valuation $(k-1)/k$, or $Q_f=1$.

(2) If $k=\infty$, every composition of $s$ in \cref{cor:inverse} contributes a multiple of $p^s$, so
$\vp(A_s)\ge s$. Assume henceforth $k<\infty$ and put $\theta=(k-1)/k$. By~\eqref{eq:Ih} and the definition of $k$,
\begin{equation}\label{eq:thetabound}
 \vp(I_h)\ge\theta h\quad\text{for all }h\ge1,\qquad\text{with equality if and only if }h=k :
\end{equation}
for $h<k$, $\vp(I_h)\ge h>\theta h$; for $h=k$, $\vp(I_k)=k-1=\theta k$; for $h>k$, $\vp(I_h)\ge h-1>h-h/k$. By
\cref{cor:inverse}, $A_s=\sum I_{h_1}\cdots I_{h_j}$ over the compositions $h_1+\dots+h_j=s$, so
$\vp(A_s)\ge\theta s$, hence $\vp(A_s)\ge\lceil\theta s\rceil$. For $s=kt$ the composition $(k,\dots,k)$ contributes
$I_k^t$, of valuation $(k-1)t$; every other composition has a part $h_b\ne k$, so the valuation of its
product, an integer, is strictly larger than $\theta kt=(k-1)t$ by~\eqref{eq:thetabound}. Thus
$A_{kt}\equiv I_k^t$ modulo $p^{(k-1)t+1}$ and $\vp(A_{kt})=(k-1)t$.

(3) By \cref{lem:trlog}, $b_h=\sum_{j\ge1}\frac hj\sum_{h_1+\dots+h_j=h}I_{h_1}\cdots I_{h_j}$. The cyclic group
$\ZZ/j$ permutes the compositions with $j$ parts; an orbit whose stabiliser has order $\mu$ has $j/\mu$ elements,
its compositions are $\mu$-fold repetitions of a composition of $h/\mu$, so $\mu\mid h$, and the orbit contributes
$\frac hj\cdot\frac j\mu=\frac h\mu\in\ZZ$ times its product. Hence $b_h-hI_h$ is a $\ZZ$-linear combination of
products $I_{h_1}\cdots I_{h_j}$ with $j\ge2$ and $h_1+\dots+h_j=h$. If $h\le k$, all parts are smaller than $k$,
so $\vp(I_{h_b})\ge h_b$ and each product is divisible by $p^h$: $b_h\equiv hI_h$ modulo $p^h$. By
\cref{thm:A,thm:B}, $\cN_h(f)\equiv hI_h$ modulo $p^h$ for $h\le k$. For $h<k$ this gives $\vp(\cN_h(f))\ge h$; for
$h=k$ and $p\nmid k$, $\vp(kI_k)=k-1$ gives $\vp(\cN_k(f))=k-1$.

(4) If $k=1$ then by~(1) $Q_f=1-\omega t$ with $\vp(\omega)=0$ and $\omega\in\Zp$. By~\eqref{eq:unit},
$(1-\omega t)\sum_sA_st^s\in1+pt\Zp[[pt]]$, that is, $A_s-\omega A_{s-1}\in p^s\Zp$ for $s\ge1$. In particular
$A_s\equiv\omega A_{s-1}$ modulo $p$, so $A_s\equiv\omega^s$ is a unit by induction.
\end{proof}

\begin{remark}[Formal groups]\label{rem:honda}
For $g=1$ the identity $\Gamma(t)(1-I(t))=1$ reads $A_s=\sum_{h=1}^sI_hA_{s-h}$. With $c_h=I_h/p^{h-1}\in\Zp$ this is
the functional equation, in the sense of Honda~\cite{Honda}, satisfied by the series
$\ell(\tau)=\sum_{s\ge0}A_s\tau^{p^s}/p^s$ for the type $p-\sum_{h\ge1}c_hT^h$; the height of the corresponding
one-dimensional formal group over $\Zp$ is the least $h$ with $c_h$ a unit, which is the integer $k$ of
\cref{thm:D}. In the hypersurface cases treated by Stienstra~\cite{Stienstra}, it is the \emph{power}
coefficients that occur in the corresponding geometric logarithm. We make no identification of the two
logarithms for powers and sums. Their common height here follows from the common factor $Q_f$. \Cref{thm:D} shows
that the slopes below one of the point count are governed by $k$ for every Laurent polynomial with one interior
point. The remark is not used elsewhere.
\end{remark}

\section{Mixed products over finite fields}\label{sec:finite}

We prove \cref{thm:F}. The length of the circle for $\FF_{Q^r}$ is $ar$. Its initial point
determines a coefficient twist. Keeping track of that twist before marking gaps will give the full modulus
even when $p\mid a$.

\subsection{Linear blocks over the unramified ring}
For a power factor take the single digit $f_j^{p-1}$ and for a sum take the indexed list
$(\Lambda_j^b)_{0\le b<p}$. Let $\cD$ consist of products of one digit from each factor, retaining
multiplicities. All digits are supported in $(p-1)\Delta$. Distributing the products in~\eqref{eq:Gs}
shows that $G_s=\prod_jG_{j,s}$. No coefficient twist occurs in this identity.

For a digit $D$ define $R_0(D)=D$ and
\[
 R_h(D)=D(x)^{p^h}-(\sigma D)(x^p)^{p^{h-1}}\quad(h>0),\qquad
 D(x)^{p^i}=\sum_{h=0}^i(\sigma^{i-h}R_h(D))(x^{p^{i-h}}).
\]
The second formula telescopes. Since $D(x)^p\equiv(\sigma D)(x^p)$ modulo $p$, the proof of
\cref{lem:Ra} gives $\vp(R_h)\ge h$ coefficientwise and support in $(p-1)p^h\Delta$.
Use these twisted summands in \cref{def:config,def:Ih} to define $I_h$ for connected configurations
starting at position zero. An interval of length $h$ starting at $c$ has the same summands with
$x$ replaced by $x^{p^c}$ and all coefficients acted on by $\sigma^c$. The covering argument of
\cref{lem:config} gives $\vp(I_h)\ge h-1$. The intermediate exponents in \cref{prop:blocks} depend only
on supports and are again indexed by $J$ by \cref{lem:shift}. Thus lengths $h_1,\dots,h_d$ in that order
contribute the matrix
\[
 \sigma^{h_1+\dots+h_{d-1}}(I_{h_d})\cdots\sigma^{h_1}(I_{h_2})I_{h_1}
\]
to $\gamma_{h_1+\dots+h_d}$. Applied at every initial index this proves
\begin{equation}\label{eq:twistedinverse}
 \boldsymbol\Gamma(z)^{-1}=1-\boldsymbol I(z),\qquad
 \boldsymbol I(z)=\sum_{h\ge1}\boldsymbol I_h z^h,\qquad
 (\boldsymbol I_h)_{c+h,c}=\sigma^c(I_h)
\end{equation}
with all other blocks zero. A determinant monomial uses each row and each column once, so its degree
is zero modulo $a$ by summing their index differences. Applying $\sigma$ simultaneously permutes the
rows and columns. Consequently $\det(1-\boldsymbol I(z))=S(z^a)$ for a unique $S$ as asserted.
Its coefficients satisfy
\begin{equation}\label{eq:degreebound}
 \vp([T^j]S)\ge aj-ag
\end{equation}
since at most $ag$ factors of positive degree enter any monomial. These arguments apply to empty $J$ as
well, in which case $S=1$.

\subsection{Marked gaps with a coefficient twist}
Set $L=ar$, $q=p^L$, $m=p^{L-1}$. Replace $\Psi_r$ and $\mathcal T_r$ of~\eqref{eq:Psi} by
\[
 \Psi=\prod_{i=0}^{L-1}\ \sum_{D\in\cD}\big((\sigma^iD)(x^{p^i})\big)^m,\qquad
 \mathcal T=\sum_{u\in\inter(m\Delta)\cap\ZZ^n}[x^{(q-1)u}]\,\Psi.
\]
A factor at $i$ with defect $h$, $0\le h<L$, contributes
$(\sigma^{i+L-1-h}R_h(D))(x^{p^{i+L-1-h}})$ by telescoping. Give it label $i+L-1$ modulo $L$.
With the gaps of \cref{def:circ}, let $S_d$ be the contribution to $\mathcal T$ from configurations with
$d$ uncovered gaps. Then $S_0\in p^L\mathcal O$ by \cref{lem:linearise}. For a cut at an uncovered gap
$c$, the factor at relative position $j$ has $h\le j$ and twist $\sigma^{c+j-h}$, since $a\mid L$.
Its exponent is rescaled as in \cref{lem:rescale}. More precisely, in that proof the same exponents
$w_j$ are used on the two sides and their coefficients agree with those of the linear configuration
twisted by $\sigma^c$. Thus the marked contribution starting at $c$ is the trace on copy $c$ of the
degree-$L$ coefficient of $\boldsymbol I(z)^d$. Each of the $a$ possible starting indices occurs $r$
times among the $L$ cuts. Counting markings exactly in $\mathcal O$ gives
\[
 d S_d=r[z^L]\tr(\boldsymbol I(z)^d)\quad(d\ge1),\qquad
 \sum_{d=1}^L S_d=-r[z^L]\log S(z^a)=-[T^r]T S'(T)/S(T).
\]
Here we used \cref{lem:trlog} in characteristic zero. The calculation of the marked terms is exact
before reducing modulo $p^L$.

\subsection{Faces of the mixed product}
For a face $\tau$ exposed by a linear form, let $\tau_j$ be the face of $\Delta_j$ maximising the
same form. Then $\tau=\sum_j\tau_j$ and $f_\tau=\prod_j(f_j)_{\tau_j}$ by equality in the sum of the
support bounds. Similarly the part of $\Psi$ on $m(q-1)\tau$ is the product of the corresponding
face contributions for the individual factors. At a Teichm\"uller point $x\in\mu_{q-1}^n$ we show that
each equals modulo $p^L$ the indicator that $(\bar f_j)_{\tau_j}(\bar x)\ne0$.

For powers, put $y=(f_j)_{\tau_j}(x)$. The value is
$\big(\prod_{i=0}^{L-1}\sigma^i y\big)^{(p-1)m}$, where $\sigma$ now denotes also Frobenius on
$\mathbf W(\FF_q)$. The product is in $\Zp$ and is a unit exactly when $y$ is. The assertion follows from
Euler's theorem modulo $p^L$ and $(p-1)m\ge L$.
For sums with $0\in\tau_j$ the exposing maximum is zero, so all digit contributions are obtained using
$(\Lambda_j)_{\tau_j}$, including the constant digit. With $y_i=(\sigma^i((\Lambda_j)_{\tau_j}(x)))^m$
we have $y_L=y_0$ and $y_{i+1}\equiv y_i^p$ modulo $p^L$. Hence \cref{lem:digitsum} applies by its
proof. For $0\notin\tau_j$ the maximum is positive, so only digit $p-1$ can attain the required face.
The power argument applies with $y=(\Lambda_j)_{\tau_j}(x)$, which differs from $(f_j)_{\tau_j}(x)$
by a sign.

Averaging now gives $1-N_\tau(q)/(q-1)^n$ modulo $p^L$ by character orthogonality. As in
\cref{prop:trace}, \cref{lem:euler} converts these face sums into $\mathcal T$, using
$(q-1)^n\equiv(-1)^n$ modulo $p^L$. We obtain $\mathcal T\equiv\cN^{(Q)}_r$ modulo $p^L$.
This proves part~(1).

\subsection{The low-slope factor and the entrywise congruence}
By~\eqref{eq:degreebound}, $S$ converges on $|T|<p^a$. As in the proof of \cref{thm:C}, rationality over
$\FF_Q$ and integral Euler products give the finite signed list of integral reciprocal roots.
Apply \cref{prop:comparison} with radius $p^a$, threshold $\vp(\omega)<a$ and precision $p^{ar}$.
Indeed the error series then converges on this larger disc, \cref{lem:orders} is unchanged, and in
\cref{lem:division,lem:zerofree} one takes $\rho<p^a$ and lets $\rho$ tend to $p^a$, obtaining the bound
$|U_j|\le p^{-aj}$. This proves $S=P\,U$ with the asserted properties. Now
\[
 P(z^a)\boldsymbol\Gamma(z)=U(z^a)^{-1}\operatorname{adj}(1-\boldsymbol I(z)).
\]
Every cofactor at degree $s$ has valuation at least $s-(ag-1)$ by the same argument as
in~\eqref{eq:degreebound}, and the inverse unit preserves that bound. Taking the block from $0$ to $s$
modulo $a$ proves part~(2).

\subsection{Multiplicity and the sum of slope defects}
Let $d=\deg P$. The coefficient $[T^d]S$ has valuation $a\sum_{\lambda}m_\lambda\lambda$.
Indeed the term $[T^d]P$ is the signed product of all reciprocal roots. Replacing any $j>0$ of these by a
coefficient $[T^j]U$ strictly increases the valuation because the omitted roots have valuation less than $a$.
Equation~\eqref{eq:degreebound} gives the sum bound in part~(3).

For the integrality assertion it is essential to account for the normalisation by $a$. Truncate
$\boldsymbol I$ at height $H$ and define $S_H$ by $\det(1-\boldsymbol I_{\le H}(z))=S_H(z^a)$.
All slopes of $P$ occur with their multiplicities for $S_H$ once $H$ is large. To see this, choose a
rational $\lambda_0<1$ strictly above all these slopes. Coefficients of degrees $aj\le H$ in $z$ are
unchanged, whereas for $aj>H$ the bound $aj(1-\lambda_0)-ag$ tends uniformly to infinity. Thus for all
rational $\lambda\le\lambda_0$ the maxima in~\eqref{eq:zerocount} on $|T|\le p^{a\lambda}$ agree for
$S$ and $S_H$ once $H$ is large. If $P=1$ there is nothing to prove.

Over $K=\mathcal O[1/p]$ let $C$ be the $H$-block companion matrix with first block row
$(\sigma^{1-h}I_h)_{1\le h\le H}$, identity blocks immediately below the diagonal and zeros elsewhere.
Let $E$ map copy $c$ of $(K^g)^H$ to copy $c+1$ by $\sigma^c C$. Then
\[
 S_H(z^a)=\det(1-zE)=\det(1-z^a M),\qquad
 M=(\sigma^{a-1}C)\cdots(\sigma C)C
\]
where the last product has $a$ terms. For the first equality eliminate slots $2,\dots,H$ from
$1-zE$. Slot $h$ at copy $c$ becomes $z^{h-1}$ times slot one at copy $c+1-h$, so the resulting term
entering copy $c+1$ is $-z^h\sigma^{c+1-h}I_h$ as required. The eliminated triangular block has
determinant one. The second equality follows by eliminating copies $1,\dots,a-1$ in order, also with
identity pivots.

The $\sigma^{-1}$-semilinear map $B(v)=\sigma^{-1}(Cv)$ satisfies $B^a=M$. For each finite slope
$\lambda$ the corresponding primary subspace of $M$ is defined over $K$, since valuation is constant on
Galois orbits. It is preserved by $B$: over an algebraic closure, extend $\sigma^{-1}$ to the closure.
The commuting relation $BM=MB$ carries a generalised eigenspace at $\omega$ into that at
$\sigma^{-1}\omega$, of the same valuation. On this subspace $M$ and $B$ are invertible. In a $K$-basis
the determinant valuation of $M$ there equals $a$ times the determinant valuation of the matrix of $B$
in semilinear coordinates. This latter valuation is integral because $K$ is unramified. Thus
$m_\lambda\lambda\in\ZZ$, proving part~(3).

\subsection{One interior point}
For $g=1$ first define $k$ from the $I_h$ as in \cref{thm:D}. For $s\le k$ the terms in the composition
formula for $A_s$ other than $I_s$ have valuation at least $s$. This identifies $k$ with the minimum in
\cref{thm:F}. If $k=\infty$, all $A_s$ have valuation at least $s$ and all coefficients of $S$ have
valuation at least $aj$ in degree $j$, so $P=1$. Otherwise put $\theta=(k-1)/k$. As
in~\eqref{eq:thetabound}, $\vp(I_h)-\theta h$ is nonnegative and vanishes only at $h=k$.
On compositions this proves the asserted bounds and
\[
 A_{kt}\equiv\prod_{j=0}^{t-1}\sigma^{jk}I_k\pmod {p^{(k-1)t+1}\mathcal O}.
\]
For $S(z^a)$ the valuation of each term minus $\theta$ times its degree is likewise nonnegative.
The largest degree with equality is $ak$. Indeed at that degree equality requires choosing the $k$-th
coefficient in every column. This is a single determinant term from translation by $k$ on $\ZZ/a$.
The permutation has $\gcd(a,k)$ cycles, giving the signed coefficient
$(-1)^{\gcd(a,k)}N_{\mathcal O/\Zp}(I_k)$ including the minus signs in $1-\boldsymbol I$.
By~\eqref{eq:zerocount} the first $k$ slopes of $S(T)$ are $\theta$. They exhaust the bound of part~(3).
Since all positive-degree terms from $U$ have strictly higher weighted valuation,
$\pi_k$ has the same leading term, and $I_k\equiv A_k$ modulo $p^k$. This proves part~(4) and completes
the proof of \cref{thm:F}. \hfill$\square$

\begin{corollary}[Finite precision]\label{cor:precision}
Fix a rational $0\le b<1$ and put $N=\lfloor g/(1-b)\rfloor$. All slopes $\lambda\le b$ and their
multiplicities are determined by $\gamma_0,\dots,\gamma_{aN}$ modulo $p^{1+\lfloor abN\rfloor}$.
\end{corollary}
\begin{proof}
At $|T|=p^{a\lambda}$, $\lambda\le b$, the weighted valuation of every coefficient of degree $j>N$
is at least $aj(1-b)-ag>0$ by~\eqref{eq:degreebound}. Such terms cannot attain the minimum, since the
constant term is one. For $j\le N$, an error divisible by $p^{1+\lfloor abN\rfloor}$ has strictly
positive weighted valuation as well. The stated input gives these coefficients by formal inversion and
determinant, with no divisions by nonunits. Apply~\eqref{eq:zerocount} for all $\lambda\le b$.
\end{proof}

\begin{example}[Height and extension degree both divisible by $p$]\label{extra:aux1}
Let $p=a=2$, choose a primitive cube root of unity $w\in \mathbf W(\FF_4)$, and consider the power rule for
$f=x^3+y^3+w$. The unique interior point is $(1,1)$. We have $A_1=0$, $A_2=6w$, so $k=2$.
The projective cubic has no affine $\FF_4$-point since all cubes in $\FF_4$ are zero or one.
There are three points at infinity, giving trace $2$. The curve is smooth, hence its polynomial is
$1-2T+4T^2$. The toric orbit computation in \cref{rem:toric} works over every $\FF_{4^r}$ and gives
the same trace modulo $4^r$. By the comparison principle this polynomial is $P$.
Indeed its reciprocal roots both have normalised slope $1/2$. The norm congruence gives
$4\equiv N(6w)=36\pmod8$ with positive sign since $\gcd(a,k)=2$.
\end{example}

\section{Kummer characters and the slope defect}\label{sec:kummer}
The first step tracks supports before expanding a closed path.

\subsection{Support during one turn}
For the factor with index $j$ at position $c$ put
\[
 d_{j,c}=p\theta_{j,c+1}-\theta_{j,c},\qquad
 E_c=\sum_j d_{j,c}\Delta_j.
\]
Every $d_{j,c}$ lies in $\{0,\ldots,p-1\}$, with $p-1$ for a sum factor.
We interpret $0\Delta_j$ as $\{0\}$. Telescoping the coefficients of each polytope gives
the Minkowski identities
\begin{equation}\label{eq:kummer-support}
 E_c+\mathcal P_c=p\mathcal P_{c+1},\qquad
 \mathcal P_c+\sum_{i=0}^{s-1}p^i E_{c+i}=p^s\mathcal P_{c+s}.
\end{equation}
When $b\mid s$, the sum on the left after removing $\mathcal P_c$ equals
$(p^s-1)\mathcal P_c$ by the same computation.

For each $c$ take a list $\cD_c$ of products with one choice from every factor.
The power factor contributes $f_j^{d_{j,c}}$, and the sum factor contributes
$\Lambda_j^u$ for $0\le u<p$. The lists are indexed, retaining repetitions.
Every digit in $\cD_c$ has support in $E_c$. Expanding the digits gives
\[
 G_{c,s}=\prod_{i=0}^{s-1}\sum_{A\in\cD_{c+i}}A(x)^{p^i}.
\]
Use the defects $R_h$ of \cref{sec:finite}. For $A\in\cD_{c+i}$ the defect $R_h(A)$
is divisible by $p^h$ with support in $p^h E_{c+i}$. Its contribution at position $i$
of this expansion is
$(\sigma^{i-h}R_h(A))(x^{p^{i-h}})$ for $0\le h\le i$.

We verify the matrix multiplication rule with the shifted index sets. In a term
with total exponent $p^s u-v$ and an uncovered gap at $t$, write $e$ for the total
exponent before the gap. Every exponent after the gap is divisible by $p^t$. Thus
\[
 (e+v)/p^t\in p^{s-t}u+\ZZ^n=\beta_{c+t}+\ZZ^n .
\]
Moreover $e\in\sum_{i<t}p^i E_{c+i}$ and $v\in\inter(\mathcal P_c)$.
Adding a small open ball about $v$ in \eqref{eq:kummer-support} shows that
$(e+v)/p^t\in\inter(\mathcal P_{c+t})$. This determines a unique intermediate index.
Conversely the exponents of successive blocks telescope to the desired total.
A cut with $J_{c+t}$ empty therefore contributes zero.

Write $I_{c,h}$ for the matrix formed by extracting $x^{p^h u-v}$ from
the sum over the connected configurations starting at $c$ with length $h$,
before applying the starting coefficient twist. The covering argument of
\cref{lem:config} gives
\begin{equation}\label{eq:kummerinverse}
 \boldsymbol\Gamma(z)^{-1}=1-\boldsymbol I(z),\quad
 \boldsymbol I(z)=\sum_{h\ge1}\boldsymbol I_h z^h,\quad
 (\boldsymbol I_h)_{c+h,c}=\sigma^c I_{c,h},\quad
 \vp(I_{c,h})\ge h-1
\end{equation}
entrywise. Indeed, a block beginning $t$ positions later uses $\cD_{c+t+i}$ in
relative position $i$ and receives the additional twist $\sigma^t$.
All matrices act on the direct sum of the $a$ copies, of total dimension $B$.
In the determinant of $1-\boldsymbol I$ the sum of index changes of a permutation is
zero modulo $a$. Applying $\sigma^b$ shifts the copies by $b$, since the
untwisted matrices are $b$-periodic in $c$. Thus for a unique $S\in1+T\mathcal O_b[[T]]$,
\begin{equation}\label{eq:kummer-degree}
 \det(1-\boldsymbol I(z))=S(z^a),\qquad \vp([T^j]S)\ge aj-B.
\end{equation}
The inequality uses at most $B$ positive-degree entries in any determinant term.

\subsection{The shift of the circular labels}
Put $L=ar$, $q=p^L$, $m=p^{L-1}$. The indexing in the following product is
important. Its factor at $i$ has label $i+L-1$ on the circle, so its digits are
taken from $\cD_{i-1}$. Set
\[
 \Psi=\prod_{i=0}^{L-1}\sum_{A\in\cD_{i-1}}
        \big((\sigma^i A)(x^{p^i})\big)^m,\qquad
 \mathcal T=\sum_{u\in\inter(m\mathcal P_{-1})\cap(\beta+\ZZ^n)}
                 [x^{(q-1)u}]\Psi.
\]
The support of $\Psi$ is contained in $m(q-1)\mathcal P_{-1}$ by
\eqref{eq:kummer-support}. Its coefficient twists after the defect expansion are
$\sigma^{i+L-1-h}$ at defect $h$, as in \cref{sec:finite}. Fully covered configurations
contribute zero modulo $p^L$.

For a cut at a free gap $c$ represented in $\{0,\ldots,L-1\}$, place position $j$
at label $c+j$. Write $\hat e_j=i+L-1$ for its old integral label, $h_j\le j$ for its
defect, and $w_j$ for an exponent in the defect polynomial. The twists of the
coefficients agree with $\sigma^{c+j-h_j}$ because $a\mid L$. The corresponding exponents
on the two sides of the cut are
\[
 e=\sum_j p^{\hat e_j-h_j}w_j,\qquad e'=\sum_j p^{j-h_j}w_j .
\]
We have $e\equiv p^c e'\bmod (q-1)\ZZ^n$. Since
$p^c\beta_c\equiv\beta\bmod\ZZ^n$ and $(q-1)\beta_c$ is integral, the first condition
$e\in(q-1)(\beta+\ZZ^n)$ is equivalent to $e'\in(q-1)(\beta_c+\ZZ^n)$.

For the interior condition, $p^{-h_j}w_j$ belongs to $E_{c+j}$. The two total support
polytopes obtained by multiplying these summands by $p^{\hat e_j}$ and $p^j$ are
$m(q-1)\mathcal P_{-1}$ and $(q-1)\mathcal P_c$ respectively. Given a nonzero real
linear form, a sum attains the maximum on either polytope precisely when
each summand before scaling attains its own maximum on $E_{c+j}$. All scaling
factors are positive. Existence of a supporting form at $e$ is therefore equivalent
to existence of one at $e'$. Both polytopes have full dimension. This proves the
equivalence of the two interior conditions even when some $E_{c+j}$ have smaller dimension.

After the cut the required exponent is consequently $(q-1)u$ for $u\in J_c$.
With $S_d$ the contribution to $\mathcal T$ of configurations with $d$ free gaps,
the marked-gap calculation of \cref{prop:circular} now gives
\[
 dS_d=r[z^L]\tr(\boldsymbol I(z)^d)\quad(d>0).
\]
Indeed, each starting index modulo $a$ occurs $r$ times and the shifted
diagonal coefficient is the trace on precisely that copy. Summing the exact
identities in characteristic zero before reduction gives
\begin{equation}\label{eq:kummer-marked}
 \mathcal T\equiv-r[z^L]\log S(z^a)=-[T^r]T S'(T)/S(T)\pmod{p^L}.
\end{equation}

\subsection{The character on a face}
All polytopes $\mathcal P_c$ have the same normal fan. For the face of $\mathcal P_{-1}$
given by the same exposing form as $\tau\le\mathcal P_0$, let $\Psi_\tau$ denote the
corresponding face part of $\Psi$ after scaling by $m(q-1)$. Character orthogonality
extracts exponents congruent to $(q-1)\beta$ modulo $(q-1)\ZZ^n$. The face
inclusion-exclusion of \cref{lem:euler} therefore gives the equality
\[
 \mathcal T=\frac{(-1)^n}{(q-1)^n}
 \sum_{\varnothing\ne\tau\le\mathcal P_0}(-1)^{\dim\tau}
 \sum_{x\in(\FF_q^\times)^n}[x]^{-(q-1)\beta}\Psi_\tau([x]).
\]
The ratio preceding the sums is one modulo $p^L$.

The face part separates into products by maximising the exposing form in every
factor. For a power factor put $y=(f_j)_{\tau_j}([x])$ and write $\sigma$ also for
the Witt Frobenius over $\FF_q$. Its contribution is
\[
 \prod_{i=0}^{L-1}(\sigma^i y)^{m d_{j,i-1}}.
\]
A zero exponent contributes one, even if the face polynomial vanishes identically.
Since $\sigma^i y\equiv[\bar y]^{p^i}\bmod p$, raising to $m$ gives equality
modulo $p^L$ with the corresponding power of the Teichm\"uller lift. The total
exponent is
\[
 m\sum_{i=0}^{L-1}p^i d_{j,i-1}=m(q-1)\theta_{j,-1}
                  \equiv(q-1)\theta_j\pmod{q-1},
\]
where $p^{L-1}\theta_{j,-1}\equiv\theta_j\bmod\ZZ$. Both exponents are positive,
so this works also for $\bar y=0$.
For a sum factor the argument of \cref{sec:finite} applies. If the face contains
zero the geometric digit sums telescope at a nonzero denominator, and each
vanishes modulo $p$ at a zero denominator. Otherwise only the top digit survives
on that face. The result in either case is the nonvanishing indicator, which equals
$[(\bar f_j)_{\tau_j}(x)]^{q-1}$ since $\theta_j=1$. Combining the face identity
with \eqref{eq:kummer-marked} proves part (1).

\subsection{Rationality and the low-slope factor}
We give details since replacing signed point counts by multiplicative character
sums changes the coefficient field. Choose a common denominator $d\mid Q-1$.
On the open subset of the split torus where all face polynomials are nonzero,
take the invertible function
\[
 H_\tau=x^{-d\beta}\prod_j(\bar f_j)_{\tau_j}^{d\theta_j}.
\]
An empty open contributes zero. The finite \'etale cover $y^d=H_\tau$ has
constant group $\mu_d$. At a rational point over $\FF_q$, the $q$-power action
on a root multiplies it by $H_\tau(x)^{(q-1)/d}\in\mu_d$. Take the character
summand of the direct image of the constant sheaf giving this eigenvalue under
the chosen identification of $\mu_d$ with roots of unity in characteristic zero.
Indeed on functions on the roots the pullback by the power map sends the function
$y\mapsto\chi(y/y_0)$ to its multiple by $\chi(H_\tau(x)^{(q-1)/d})$ for a fixed
root $y_0$. The character is chosen to match the Teichm\"uller identification.
This yields exactly the summand of \eqref{eq:kummer-count}. The
Grothendieck trace formula \cite[Tag 03UY, Theorem 64.20.2]{KummerTrace}
applies to these sheaves with auxiliary prime $\ell\ne p$ containing the required
roots in $\Ql$ (one can take $\ell\equiv1\bmod d$). It gives rationality of
$\exp(-\sum_{r\ge1} C_rT^r/r)$ over the auxiliary local field.

The series has coefficients in the cyclotomic field of $d$-th roots by its
definition. A rational series over an extension of that field is rational over
the field itself. In fact its shifted coefficient sequences span a finite-dimensional
space over the extension, and the rank of their matrix, detected by finite
minors, is unchanged over the original field. The resulting linear recurrence
proves the assertion. The closed point Euler products of the character summands
have roots of unity as local eigenvalues. Hence both the series and its inverse
have integral coefficients in the chosen $p$-adic embedding. They converge for
$|T|<1$, so after cancellation all reciprocal roots and poles are integral.
Moreover the values of \eqref{eq:kummer-count} lie in $\mathcal O_b$.

Apply \cref{prop:comparison} over $\mathcal O_b[1/p]$ with radius $p^a$ and
precision $p^{ar}$ as in \cref{sec:finite}. The coefficient field is complete
and the slope cutoff is invariant under its absolute Galois group. The disc
argument uses only the valuation, and gives $S=P\,U$ with
$U\in1+QT\mathcal O_b[[QT]]$. In
\[
 P(z^a)\boldsymbol\Gamma(z)=U(z^a)^{-1}\operatorname{adj}(1-\boldsymbol I(z))
\]
the cofactors have valuation at least $s-(B-1)$ in degree $s$ by
\eqref{eq:kummerinverse}. This proves part (2). Taking the coefficient of degree
$\deg P$ in $S$, the leading coefficient of $P$ has strictly smaller valuation
than every term involving a positive-degree coefficient of $U$.
Thus \eqref{eq:kummer-degree} gives $\sum m_\lambda(1-\lambda)\le B/a=D/b$.
\subsection{Why the orbit length occurs}
We prove the integrality in (3) without assuming equal block sizes. Truncate
$\boldsymbol I$ at degree $H$ and set
$\det(1-\boldsymbol I_{\le H}(z))=S_H(z^a)$.
By \eqref{eq:kummer-degree} the truncations have the same slopes up to any fixed
threshold $\eta<1$ as $S$ once $H$ is large. Indeed the coefficients of degrees
$aj\le H$ in $z$ agree, and for $aj>H$ the weighted valuations are at least
$aj(1-\eta)-B$, which is eventually positive. Choose $\eta$ above all slopes of $P$.
If $P=1$ there is nothing to prove.

Let $K=\mathcal O[1/p]$ and $V_c=K^{J_c}$. At index $c$ put
$W_c=\bigoplus_{h=1}^H V_{c+1-h}$. Define a rectangular map $A_c:W_c\to W_{c+1}$
by sending the entries $v_h$ to
\[
 \bigg(\sum_{h=1}^H \sigma^{c+1-h}(I_{c+1-h,h})v_h,\ v_1,\ldots,v_{H-1}\bigg).
\]
Write $E$ for the direct cyclic operator with these blocks, mapping index $c$ to
$c+1$. Then
\[
 S_H(z^a)=\det(1-zE)=\det(1-z^a M),\qquad M=A_{a-1}\cdots A_0.
\]
For the first equality eliminate slots $2,\ldots,H$ from $1-zE$ in order. Slot $h$
at $c$ becomes $z^{h-1}$ times slot one at $c+1-h$, giving exactly the degree-$h$
term of \eqref{eq:kummerinverse}. The pivots form a triangular block with determinant
one. Eliminating copies $1,\dots,a-1$ instead gives the second equality by substitution,
also with identity pivots. Neither argument requires square $A_c$.

Since $W_{c+b}=W_c$ and $A_{c+b}=\sigma^b A_c$, the operator
$C=A_{b-1}\cdots A_0$ on $W_0$ satisfies
\[
 M=(\sigma^{a-b}C)\cdots(\sigma^b C)C
\]
with $e=a/b$ factors, understood as $M=C$ if $e=1$. Thus the $\sigma^{-b}$-semilinear
map $v\mapsto\sigma^{-b}(Cv)$ has $e$-th power $M$. As in \cref{sec:finite}, each
finite-slope primary subspace is defined over $K$ and stable under this map. On the
subspace of normalised slope $\lambda$ its $e$-th power has determinant valuation
$a m_\lambda\lambda$. This valuation is $e$ times an integer because $K$ is unramified.
It follows that $b m_\lambda\lambda\in\ZZ$, as required. For example the factor $b$
cannot be dropped in \cref{ex:kum-jacobi} below.

\subsection{An orbit with a single interior point}
Let $D=1$ and choose $0\le c_*<b$ as in the statement. The nonzero spaces occur
at indices $c_*+jb$, $0\le j<e$, and are one-dimensional. Any block joining two
of them has length divisible by $b$. Put $L_h=I_{c_*,bh}$. Then
$\vp(L_h)\ge bh-1$. If $h$ is at most the first index with equality, each composition
of $h$ with at least two parts has all its block valuations at least $b$ times
the corresponding part. The composition formula therefore gives
$A_h\equiv L_h\bmod p^{bh}$ up to and including this index, identifying it with $k$.

When $k=\infty$ all entries contribute valuation at least their degree in $z$, so
$P=1$ and $\vp(A_h)\ge bh$. Otherwise put $\rho=1-1/(bk)$. Then
$\vp(L_h)-\rho bh$ is nonnegative with equality only for $h=k$.
This gives $\vp(A_h)\ge\lceil\rho bh\rceil$, with equality for $k\mid h$
by uniqueness of the composition using only $k$'s. For the determinant the
largest possible degree of weight zero in $z$ is $ebk=ak$. There is exactly
one term at this degree of weight zero, using the length-$bk$ entry from
each active copy. Its permutation is translation by $k$ on $\ZZ/e$, hence
has $\gcd(e,k)$ cycles. By \eqref{eq:zerocount} there are $k$ reciprocal roots
of $S(T)$ of normalised slope $\rho$ and none of smaller slope. They exhaust
the bound $D/b$ and belong to $P$. Since $U$ has strictly positive weight
in positive degree, the same term gives the leading coefficient of $P$
to first nonzero precision,
\[
 \pi_k\equiv(-1)^{\gcd(e,k)}
 N_{\mathcal O/\mathcal O_b}\big(\sigma^{c_*}A_k\big)
            \pmod {p^{\,e(bk-1)+1}}.
\]
This completes the proof of \cref{thm:kummer}. \hfill$\square$

\begin{corollary}[Precision for an orbit]\label{cor:orbit-precision}
Fix a rational $0\le\eta<1$ and let $N=\lfloor D/(b(1-\eta))\rfloor$.
The slopes up to and including $\eta$, with multiplicities, are determined
by the $\gamma_{c,s}$ for $0\le c<b$, $0\le s\le aN$, modulo
$p^{1+\lfloor a\eta N\rfloor}$.
\end{corollary}
\begin{proof}
For $j>N$ the weighted lower bound $aj(1-\eta)-B$ is positive. For $j\le N$
the indicated error likewise has strictly positive weight. Inversion of the
matrix series with identity constant term and evaluation of a determinant
preserve the indicated precision. Apply \eqref{eq:zerocount} for each radius
$p^{a\lambda}$ with $\lambda\le\eta$.
\end{proof}

\begin{example}[An orbit of length two]\label{ex:kum-jacobi}
Take $p=2$, $Q=4$, $f=1-x$ on $[0,1]$, $\theta=2/3$ and $\beta=1/3$.
Then $J_0=\{1/3\}$, $J_1=\varnothing$ and $A_1=[x](1-x)^2=-2$.
Thus $b=2$, $D=k=1$ and the single normalised slope is $1/2$.
The two vertices give zero character sums since their characters are nontrivial.
In the open torus the two elements of $\FF_4^\times$ other than one each
give character value one, so $C_1=-2$ as predicted modulo four.
For this orbit $m_\lambda(1-\lambda)=1/2$.
\end{example}

\section{Transfers for periods with any number of rows}\label{sec:kumapply}
The higher Hasse--Witt matrices of tuples and cyclic covers have also been studied
by Varchenko and Zudilin \cite{VZtuples} and Varchenko \cite{VKZ}.
Here we use the character trace and its entire slope-$<1$ factor to compare
different sequences, including at primes where their first terms are nonunits.

\begin{lemma}[Transfer of a low-slope factor]\label{lem:kumtransfer}
Suppose two instances of \cref{thm:kummer} over the same field have signed counts
congruent modulo $Q^r$ for every $r\ge1$. Their low-slope polynomials coincide and
their series $S_1,S_2$ satisfy
\[
 S_1/S_2\in 1+QT\mathcal O[[QT]].
\]
For $a=1$ and one interior point in both instances, let $U_s,V_s$ be the two
coefficient sequences starting at one. Then there are $e_j\in\Zp$ such that
\begin{equation}\label{eq:kumtransfer}
 U_s=V_s+\sum_{j=1}^s p^j e_j V_{s-j}\qquad(s\ge1).
\end{equation}
The two sequences have the same height. For finite height $k$ we have
$U_{kt}\equiv V_{kt}\bmod p^{(k-1)t+1}$ for every $t\ge1$.
\end{lemma}
\begin{proof}
Apply the comparison principle to $S_1$ and the signed eigenvalues from the
second instance. It gives the same zeros with multiplicity on $|T|<p^a$ as for
$S_2$. The polynomials have constant term one and hence are equal. Cancelling them
leaves a quotient of two invertible series in $1+QT\mathcal O[[QT]]$. In the scalar
case $S_2/S_1$ is the quotient of the generating series of $U$ and $V$, proving
\eqref{eq:kumtransfer}. The common polynomial determines the height. Each correction
in degree $kt$ has valuation at least
$j+\lceil(kt-j)(k-1)/k\rceil\ge(k-1)t+1$.
\end{proof}

\subsection{A third truncation of the trinomial periods}
Let $p$ be odd, $d\ge2$, $t\in\Zp^\times$, and $a_i,b_i\in\Zp$ with
$a_i-b_i\in\Zp^\times$. One of the two entries in a row may vanish modulo $p$.
Set
\[
 \begin{gathered}
 f_i(z)=(1-a_i z)(1-b_i z),\qquad
 l_i(X)=X+\frac{a_i+b_i}{2}+\frac{(a_i-b_i)^2}{16X},\qquad L=t\prod_i l_i(X_i),\\
 F_s=\sum_{j=0}^{p^s-1}\CT(L^j),\qquad B_s=\CT((1-L)^{p^s-1}),\qquad
 R_s=\sum_{j=0}^{p^s-1}t^j\prod_{i=1}^d\left([z^j]f_i(z)^{(p^s-1)/2}\right).
 \end{gathered}
\]
The respective initial terms are one.

\begin{theorem}[Three period sequences]\label{thm:threeperiod}
The three sequences $F,B,R$ have the same slope-$<1$ polynomial. Every ordered
pair satisfies \eqref{eq:kumtransfer} and the leading congruence of
\cref{lem:kumtransfer} at all multiples of the common finite height. For the good
reciprocal fibre of \cref{thm:E} with $d=4$ and $t=1$, the additional sequence $R$
satisfies the same trace congruence, the same order-ten recurrence
\eqref{eq:orderten} and the same height criterion.
\end{theorem}

\begin{proof}
\emph{The character model.}
Put $q=p^r$, $\eta$ the quadratic character of $\FF_q$ with $\eta(0)=0$,
$\epsilon_i=\eta(a_ib_i)$ using reduction, and
\[
 T=\sum_{\substack{z_i\in\FF_q^\times\\\prod_i z_i=\bar t}}
      \prod_{i=1}^d\eta(f_i(z_i)),\qquad
 e_j=e_j(\epsilon_1,\dots,\epsilon_d)
\]
with $e_j$ the elementary symmetric functions. Apply \cref{thm:kummer} to
$f_i(z_i)$, now with $z_i=x_i$ for $i<d$, $z_d=t/(x_1\cdots x_{d-1})$.
Use weights $\theta_i=1/2$ and shift $\beta=0$. Let $v_1,\dots,v_{d-1}$ be
the standard vectors in $\ZZ^{d-1}$ and $v_d=-\sum_{i<d}v_i$. Take the prescribed
segments $\Delta_i=[0,2v_i]$, even when a quadratic coefficient vanishes.
The weighted sum of segments is $\sum_i[0,v_i]$. It is contained in
$[-1,1]^{d-1}$ and contains zero in its interior, since the image of the open
unit cube under the surjective map with columns $v_i$ contains zero. Its only
interior lattice point is therefore zero. The constant-term condition is exactly
equality of all $d$ exponents. Hence $\gamma_{0,s}=R_s$.

\emph{The faces.}
Every proper face corresponds to a partition $(I,K,Z)$ of $[d]$ according as
the exposing form on $v_i$ is positive, negative or zero. Both $I,K$ must be
nonempty since $\sum_i v_i=0$. Conversely all such signs are attained by real
numbers of sum zero, which give a linear form by the unique dependence on the
$v_i$. Distinct sign patterns give distinct faces, since the maximising
preimage in the cube records the pattern. The dimension is $|Z|$ as every
proper subset of the $v_i$ is independent. The top and bottom faces give the
character values $\epsilon_i$ and $1$. For a free row
\[
 \sum_{z\in\FF_q^\times}\eta(f_i(z))=-1-\epsilon_i .
\]
For a quadratic this is the separable quadratic sum with the value at zero removed.
For a linear reduction the complete sum is zero and $\epsilon_i=0$.
The free rows can be summed independently by eliminating any one fixed row.
Including its face sign, the contribution is
\[
 (q-1)^{d-1-|Z|}\prod_{i\in I}\epsilon_i\prod_{i\in Z}(1+\epsilon_i).
\]
Modulo $q$, sum this expression over the proper faces. It is the negative of the
sum with a factor $-\epsilon_i$ for membership in $I$, $-1$ for $K$ and
$1+\epsilon_i$ for $Z$. Over all assignments the latter sum is zero. Over $I$
empty it is $\prod_i\epsilon_i$, over $K$ empty it is one, and over both empty it is
$\prod_i(1+\epsilon_i)$. Inclusion-exclusion gives the total proper-face
contribution $-\sum_{j=1}^{d-1}e_j$ modulo $q$. The full face adds $(-1)^{d-1}T$.

\emph{The cube model.}
The count in \cref{lem:cube} extends to these parameters as follows.
In the open cube use $\lambda_i=l_i(X_i)$ and $z_i=1/\lambda_i$. Now
$\prod_i z_i=\bar t$. The fibre size remains $1+\eta(f_i(z_i))$, by the same
quadratic discriminant calculation, since the constant coefficient in the quadratic
for $X_i$ is a unit. In the expansion of this product the full term is $T$.
For every proper subset of rows eliminate a missing coordinate using the product
condition, leaving exactly the same other terms as in \cref{lem:cube}. The zero
fibre has size $1+\epsilon_i$, also for a linear reduction of $f_i$. The proper
faces of the cube are unchanged by multiplying $L$ by a unit, so Steps 3 and 4
of that lemma give
\[
 \cN_r(1-L)\equiv(-1)^{d-1}T-\sum_{j=1}^{d-1}e_j\pmod q .
\]
The polynomial identity of Step 4 permits $\epsilon_i=0$. Both $F$ and $B$
give this count modulo $q$ by \cref{thm:A,thm:B}. The character model gives
the same congruence for $R$. Apply \cref{lem:kumtransfer}. In the reciprocal case
the trace statement follows from \cref{thm:E}. For the recurrence multiply
the generating series of $F$ by its order-ten polynomial. The result belongs
to $1+pT\Zp[[pT]]$ by \eqref{eq:orderten}, so multiplying also by the ratio of
the series of $R$ and $F$ preserves the congruence. The height statement follows
from the common polynomial and the scalar part of \cref{thm:kummer}.
\end{proof}

\begin{corollary}[Central binomial powers in arbitrary length]\label{cor:kummer-binomial}
For $d\ge2$, $t\in\Zp^\times$ and odd $p$ the following two truncations satisfy
\eqref{eq:kumtransfer} in both orders:
\[
 \sum_{j<p^s}\binom{2j}{j}^{\!d}(t/4^d)^j,\qquad
 \sum_{j\le (p^s-1)/2}\binom{(p^s-1)/2}{j}^{\!d}\big((-1)^dt\big)^j .
\]
\end{corollary}
\begin{proof}
Put $a_i=1$, $b_i=0$ in \cref{thm:threeperiod}.
Then $l_i(X)=(X+1/4)^2/X$ and $f_i(z)=1-z$, giving the two displayed
formulas by the binomial theorem.
\end{proof}

\subsection{Arbitrary rational upper parameters}
Let $0<\theta_i<1$ with denominators dividing $Q-1$, $d\ge2$,
$t\in\mathcal O^\times$ and $z_1,\ldots,z_d$ as in \cref{thm:threeperiod}.
Use the factors $1-z_i$ on $[0,v_i]$ and shift zero. Every $J_c$ is $\{0\}$:
the weighted box projects inside $(-1,1)^{d-1}$ and the diagonal of the box
meets its interior. With $N_{i,c,s}=p^s\theta_{i,c+s}-\theta_{i,c}$ the matrices
are the scalars
\[
 \gamma_{c,s}=\sum_{j=0}^{\min_i N_{i,c,s}}
          \big((-1)^dt\big)^j\prod_i\binom{N_{i,c,s}}j .
\]
All proper faces have zero character sum. In fact take $i\in I$ and $j\in K$
in the face description above, which is unchanged by the positive weights.
Multiply $z_i$ by $u\in\FF_q^\times$ and divide $z_j$ by $u$.
The top factor contributes the multiplier $[u]^{(q-1)\theta_i}$ and the bottom
factor is constant. Choosing $u$ with multiplier different from one proves
vanishing. Thus \cref{thm:kummer} applies directly to the single sum
\[
 C_r=(-1)^{d-1}
 \sum_{\substack{z_i\in\FF_q^\times\\ \prod_i z_i=\bar t}}
       \prod_i[1-z_i]^{(q-1)\theta_i}.
\]
In particular the sum of slope defects is at most one, without requiring
$p$ to fix the individual upper parameters. When it does fix them, $D=b=1$
and the scalar height classification applies. This calculation concerns the
displayed terminating binomial sums. Passing to a different truncation with
fixed rational parameters requires an additional transfer identity.

\subsection{Independent numerical checks}
The script \file{verify_kummer.py} evaluates \eqref{eq:kummer-count} by direct
enumeration in finite fields. Independently it computes the cyclic matrix and the
trace of $z\boldsymbol\Gamma'(z)\boldsymbol\Gamma(z)^{-1}$ over the integral
quadratic ring before dividing a coefficient by $a=2$. There are 36 interval
tests over $\FF_4$ through $r=3$ and 256 over $\FF_9$ through $r=2$.
The block sizes differ in 126 tests and at least one copy is empty in 90.
The same script checks 540 truncation quotients from
\cref{thm:threeperiod}, in lengths $2,3,4,5,7$ and characteristics $3,5,7,11$.

For the specific four rows of \cref{sec:family} at $p=2693$, $t=1$,
\file{kummer_2693.cpp} gives the independent residues
\[
 R_1\equiv6\,761\,791\,761,\qquad R_2\equiv3\,473\,364\,075\pmod {p^3}.
\]
To reproduce the computation set $h=(p-1)/2$ and, for one quadratic $f$,
$V=(f(z)^p-f(z^p))/p\in\Zp[z]$. Direct expansion gives
\[
 f(z)^{(p^2-1)/2}\equiv
 \sum_{k=0}^2\binom hk p^k f(z)^h V(z)^k f(z^p)^{h-k}\pmod{p^3}.
\]
For $0\le i,j<p$, the coefficient at $i+pj$ in each product uses the
coefficients at $i+pu$ in $f^h V^k$ and at $j-u$ in $f^{h-k}$ for
$0\le u\le2k$, with an out-of-range coefficient read as zero. This is the
entire range since $\deg(f^h V^k)\le p-1+2pk$. Multiplying the four resulting
coefficients and summing over $i,j$ gives $R_2$ without the trinomial recurrence.
In particular $R_1/p\equiv1001$ and $R_2/p\equiv2521$ modulo $p$, detecting
height two. The second residue agrees with those for $F_2/p$ and $B_2/p$.

\section{The reciprocal four-row family}\label{sec:family}

\Cref{thm:E} is proved here. The double-octic input follows from~\cite{SL8,SL9,SL10} and crystalline comparison
(\cref{ss:inputs}); the link between its Frobenius traces and the constant terms $H_k$ is an elementary point
count on the cube $[-1,1]^d$, carried out for any number $d$ of rows (\cref{ss:cube}); the proof is then an
application of \cref{thm:A,thm:B,thm:C,thm:D} (\cref{ss:proofE}). The numerical tests are described in
\cref{ss:numerics}.

\subsection{Input from the geometry of the double octic}\label{ss:inputs}
The notation is that of \cref{ss:thmE}. Let $p$ be a good prime, $q=p^r$, let $\eta_q$ be the quadratic
character of $\Fq^\times$ extended by $\eta_q(0)=0$, and put
\begin{equation}\label{eq:Tq}
 f_i(z)=(1-a_iz)(1-b_iz),\qquad \varepsilon_i=\eta_q(\mathfrak{a}_i),\qquad
 T_q=\sum_{\substack{z\in(\Fq^\times)^4\\ z_1z_2z_3z_4=1}}\ \prod_{i=1}^4\eta_q\bigl(f_i(z_i)\bigr),
\end{equation}
with $e_1,e_2,e_3$ the elementary symmetric functions of $\varepsilon_1,\dots,\varepsilon_4$ and
\begin{equation}\label{eq:Cq}
 \widetilde C_q=T_q+e_1+(q+1)\,e_2+e_3 .
\end{equation}
Since $\eta_q(\mathfrak{a}_i)=\eta_p(\mathfrak{a}_i)^r$, the signs $\varepsilon_i$ depend on $r$ only through its parity.

\begin{proposition}[Geometric input]\label{prop:inputs}
Let $p$ be a good prime of the reciprocal four-row family.
\begin{enumerate}
\item The polynomial $P_p(t)=\det(1-t\,\Frob_p\mid W)$ has integer coefficients and degree ten, its reciprocal
 roots have complex absolute value $p^{3/2}$, and they are permuted by $\omega\mapsto p^3/\omega$.
\item There are two algebraic integers $\nu_1,\nu_2$ of valuation at least one such that, for every $r\ge1$,
 \begin{equation}\label{eq:traceW}
  \Tr(\Frob_p^r\mid W)=-\widetilde C_q-u_r,\qquad u_r=\nu_1^r+\nu_2^r\in p^r\ZZ,\qquad q=p^r.
 \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Here is an argument avoiding the twisted trace formula. The geometric inputs are the smooth proper
cover and concentration of the middle character in degree three
\cite[Proposition~4.2]{SL8}, the untwisted trace $-\widetilde C_q$ on that character
\cite[Proposition~7.1]{SL9}, and the inversion splitting and Hodge numbers
\cite[Section~3 and Theorem~3.1]{SL10}. On the good base the two projectors are the character projector
times $(1\pm\iota^*)/2$. They descend because changing the lift of inversion with product of the square
roots fixed changes it by a deck transformation acting trivially on the character. They are self-adjoint
for the cup product. To make the comparison precise, take a finite unramified extension
over which the four unit square roots are defined. On the product
cover the lifted inversion and the sign maps extend on the smooth
model by the invariant subdivision and normalisation
\cite[\S3]{SL10}. Averaging the graphs of the lifts over the
conjugates gives a rational correspondence over the base, since
their compositions with the character projector are identical.
The degree concentration and ranks computed over $\mathbb C$
therefore pass first to the generic fibre by Betti--\'etale
comparison, and then to the special fibre by smooth proper base
change, compatibly with both projectors. The Hodge numbers of $W$, in increasing filtration index, are
$(1,4,4,1)$, obtained by substituting $d=4$ in
\cite[Theorem~3.1]{SL10}. The plus part $V^+$ has rank two and Hodge types
$(1,2),(2,1)$.

For either projector the traces of powers of Frobenius on the summand are rational by the intersection
formula for correspondences, since all other degrees vanish. Thus the Frobenius polynomials are rational
by Newton identities. Their reciprocal roots are algebraic
integers of complex absolute value $p^{3/2}$ by
\cite[Th\'eor\`eme~1.6]{DelignePurity}. Thus the rational
coefficients are integers.
The cup product restricts perfectly to each summand with multiplier $p^3$, giving the claimed symmetry.
These trace polynomials also agree with the crystalline ones: using the algebraic degree projectors of
Katz and Messing~\cite{KatzMessing} reduces the comparison of each trace to the same intersection number.
The crystalline comparison theorem~\cite{Tsuji} applies at good reduction and respects the projectors.
In particular the filtered Frobenius module of $V^+$ has its entire space in filtration one.
For any nonzero Frobenius-stable subspace $D'$ with the induced
filtration, weak admissibility \cite[\S5.5.3(i)]{FontaineWA} gives
$t_N(D')\ge t_H(D')\ge\dim D'$, where $t_N$ is the determinant valuation and $t_H$ the sum of filtration
indices. A slope subspace of slope less than one would violate this inequality. Taking $\nu_1,\nu_2$ to
be the two eigenvalues on $V^+$ proves~\eqref{eq:traceW}.
\end{proof}

\paragraph{Recovering the complementary trace.}
We spell out the fixed-point computation behind the numerical identification of the plane. On the product-one torus take the cover
$y_i^2=f_i(z_i)$ with sign group $\Gamma_0=\{\pm1\}^4$,
product character $\chi$ and projector
$e_\chi=2^{-4}\sum_{\sigma\in\Gamma_0}\chi(\sigma)\sigma^*$.
Choose $\gamma_i^2=\mathfrak{a}_i$, $\prod_i\gamma_i=1$. The lifted inversion
$\iota$ takes $(z_i,y_i)$ to $(1/(\mathfrak{a}_i z_i),y_i/(\gamma_i z_i))$.
Write $D_q$ for the sum of
$\prod_i\eta_q(\mathfrak{a}_i(z_i+z_i^q)-a_i-b_i)$ over $z_i\in\FF_{q^2}^\times$
with $z_i^{q+1}=1/\mathfrak{a}_i$ and $\prod_i z_i=1$.

The alternating trace of Frobenius composed with $\iota^*$ on the product character is $D_q$.
Indeed, apply the fixed-point formula to the $q$-power map followed by $\iota$ and a sign change $\sigma$ on the smooth proper model.
The fixed points are simple since the differential of Frobenius is zero.
There are none on the boundary because a zero coordinate would have
to equal a pole. The base coordinates satisfy precisely the norm
conditions in $D_q$. If some $y_i=0$, the two choices of $\sigma_i$
cancel in the weighted count. Otherwise each lift prescribes the unique signs
\[
 \sigma_i=\gamma_i z_i y_i^{q-1},
 \qquad (\gamma_i z_i y_i^{q-1})^2
      =\mathfrak{a}_i z_i^2 f_i(z_i^q)/f_i(z_i)=1 .
\]
Their product equals $(\prod_i y_i)^{q-1}$. Since
$f_i(z_i)/z_i=\mathfrak{a}_i(z_i+z_i^q)-a_i-b_i$ lies in $\FF_q$ and
$\prod_i z_i=1$, this product is the summand in $D_q$.
Averaging over the sixteen lifts gives the asserted trace.
Concentration in degree three changes its sign in the ordinary trace,
so the plus projector has trace $u_r=-(\widetilde C_q+D_q)/2$.
For the elliptic description, pair the rows so the signs
$\eta_p(\mathfrak a_i)$ agree within each pair. Such a pairing exists
because their product is one. Put $h_i=a_i/\gamma_i$ and
$\tau(u)=u+u^{-1}$. For a pair $\{i,j\}$ set
$Q_{ij}(v)=(v-\tau(h_ih_j))(v-\tau(h_i/h_j))$.
The roots are rational over $\FF_p$ since $\gamma_i\gamma_j$ and
$\gamma_i/\gamma_j$ are fixed by Frobenius. The two roots differ by
$(h_i-h_i^{-1})(h_j-h_j^{-1})\ne0$. A root shared between pairs
would force a forbidden transversal product, by $\prod_i\gamma_i=1$.
For the smooth projective model $E$ of the quartic
$y^2=Q_{ij}(v)Q_{kl}(v)$, the character-sum evaluation
\cite[Theorem~5.1]{SL10} gives
\begin{equation}\label{eq:elliptictrace}
 u_r=q\,a_q(E),\qquad a_q(E)=q+1-\#E(\Fq).
\end{equation}
For the displayed numerical fibre $\lift$ one can take
$E\colon y^2=\tfrac{10}{7}x(x-1)(x-\tfrac{35}{3})$.
Here is a check of this particular twist for all good primes.
Pair $1$ with $j$ and let $k,l$ be the remaining indices.
Set $t=\gamma_1\gamma_j v$ and $Y=(\gamma_1\gamma_j)^2 y$.
The four roots in $t$ are
\[
 a_1a_j+b_1b_j,\quad a_1b_j+b_1a_j,\quad
 \mathfrak a_1\mathfrak a_j(a_ka_l+b_kb_l),\quad
 \mathfrak a_1\mathfrak a_j(a_kb_l+b_ka_l).
\]
Call them $A,B,C,D$ in this order, and put $K=(B-D)/(B-A)$.
Substitution gives the following rational table, with $R$ defined
by the identity below.
\[
\begin{array}{c|rrrr|rr}
j&A&B&C&D&K&R\\ \hline
2&-17&-7&31/7&7&-7/5&28/15\\
3&23/9&25/9&65/9&-25/9&25&600/7\\
4&-6/7&-3/14&6/7&74/63&-175/81&22400/729
\end{array}
\]
In each row $\lambda=K(C-A)/(C-D)=35/3$ and
\[
 (10/7)K(K-1)(K-\lambda)=\mathfrak a_1\mathfrak a_j R^2.
\]
Consequently $x=K(t-A)/(t-D)$ and
$y'=R\gamma_1\gamma_jY/(t-D)^2$ satisfy
$(y')^2=(10/7)x(x-1)(x-\lambda)$.
This is an invertible rational change over $\FF_p$ for the chosen
pairing. The primes $2,3,5,7$ are excluded by the good-prime
conditions, and the four roots are distinct. Conversely every prime $p\ge11$
is good for this fibre. Indeed all row entries and their differences
are units there, and the absolute reduced numerators of
$\prod_i s_i-1$ run through $\{2,3,5,6,7,8,16,25\}$ by the
sixteen substitutions. The change therefore
identifies the smooth projective models over $\FF_p$ and over
every extension. The proof of \cref{prop:inputs} itself does not
require this elliptic description.

\subsection{A point count on the cube}\label{ss:cube}
The following lemma is the finite-field identity~\eqref{eq:drows}. It holds for any number of rows and uses no
reciprocity condition.

\begin{lemma}\label{lem:cube}
Let $d\ge1$, let $q=p^r$ with $p$ odd, and let $a_i\ne b_i$ in $\Zp^\times$ have distinct reductions modulo $p$,
for $1\le i\le d$. Put $b_i'=(a_i+b_i)/2$, $\xi_i=(a_i-b_i)^2/16$, $l_i(X)=X+b_i'+\xi_i/X$,
$L=\prod_{i=1}^dl_i(X_i)$, $\varepsilon_i=\eta_q(a_ib_i)$, and
\[
 T_q^{(d)}=\sum_{\substack{z\in(\Fq^\times)^d\\ z_1\cdots z_d=1}}\ \prod_{i=1}^d\eta_q\bigl((1-a_iz_i)(1-b_iz_i)\bigr).
\]
Then the Newton polytope of $1-L$ is the cube $[-1,1]^d$, its only interior lattice point is the origin, and
the following hold, where $S$ runs over subsets of $[d]=\{1,\dots,d\}$.
\begin{enumerate}
\item \textup{(The open cube.)}
 \[
  N_\Delta(q)=\#\{X\in(\Fq^\times)^d:\ \bar L(X)=1\}
  =T_q^{(d)}+\sum_{S\subsetneq[d]}(q-1)^{\,d-1-|S|}\prod_{i\in S}(-1-\varepsilon_i).
 \]
\item \textup{(Proper faces.)} The faces of the cube are indexed by a set $S\subseteq[d]$ of free coordinates
 and a choice of signs $\sigma_i\in\{\pm1\}$ for $i\notin S$; such a face $\tau$ has dimension $|S|$, and for
 $S\ne[d]$
 \[
  N_\tau(q)=(q-1)^d-(q-1)^{\,d-|S|}\prod_{i\in S}(q-2-\varepsilon_i).
 \]
\item \textup{(The alternating sum.)} With $\cN_r$ as in~\eqref{eq:Ncal} and $e_j$ the elementary symmetric
 functions of $\varepsilon_1,\dots,\varepsilon_d$,
 \begin{equation}\label{eq:cubeN}
  \cN_r(1-L)=(-1)^{d-1}T_q^{(d)}-\sum_{j=1}^{d-1}e_j+q\,\Theta_r,
 \end{equation}
 where $\Theta_r=\Theta(q,\varepsilon_1,\dots,\varepsilon_d)$ for a polynomial $\Theta$ with integer
 coefficients that depends only on $d$.
\end{enumerate}
\end{lemma}

\begin{proof}
The monomials of $L$ are the $X^w$ with $w\in\{-1,0,1\}^d$, and the coefficient of $X^w$ is
$\prod_{w_i=0}b_i'\prod_{w_i=-1}\xi_i$; at a vertex of the cube it is $\prod_{w_i=-1}\xi_i\ne0$. Hence
$\Delta(1-L)=[-1,1]^d$, with interior lattice point $0$ only. The $\xi_i$ are $p$-adic units because
$a_i\not\equiv b_i$.

\emph{Step 1: the fibres of $l_i$.} For $\lambda\in\Fq$ the equation $\bar l_i(X)=\lambda$ with $X\ne0$ is
$X^2+(b_i'-\lambda)X+\xi_i=0$. Its discriminant is
\[
 (\lambda-b_i')^2-4\xi_i=\lambda^2-(a_i+b_i)\lambda+\tfrac{(a_i+b_i)^2-(a_i-b_i)^2}{4}=(\lambda-a_i)(\lambda-b_i),
\]
and $X=0$ is not a root since $\xi_i\ne0$. Therefore
\begin{equation}\label{eq:fibre}
 \#\{X\in\Fq^\times:\ \bar l_i(X)=\lambda\}=1+\eta_q\bigl((\lambda-a_i)(\lambda-b_i)\bigr).
\end{equation}
For $\lambda=0$ this gives $\#\{X\in\Fq^\times:\ \bar l_i(X)=0\}=1+\varepsilon_i$.

\emph{Step 2: the open cube.} By~\eqref{eq:fibre}, grouping the solutions of $\bar L(X)=1$ according to
$\lambda_i=\bar l_i(X_i)$ and writing $\lambda_i=1/z_i$,
\[
 N_\Delta(q)=\sum_{\substack{\lambda\in(\Fq^\times)^d\\ \lambda_1\cdots\lambda_d=1}}\prod_{i=1}^d
 \Bigl(1+\eta_q\bigl((\lambda_i-a_i)(\lambda_i-b_i)\bigr)\Bigr)
 =\sum_{\substack{z\in(\Fq^\times)^d\\ z_1\cdots z_d=1}}\prod_{i=1}^d\Bigl(1+\eta_q\bigl(f_i(z_i)\bigr)\Bigr),
\]
because $(1/z-a_i)(1/z-b_i)=z^{-2}f_i(z)$ with $f_i(z)=(1-a_iz)(1-b_iz)$. Expanding the product,
\[
 N_\Delta(q)=\sum_{S\subseteq[d]}\ \sum_{\substack{z\in(\Fq^\times)^d\\ z_1\cdots z_d=1}}\prod_{i\in S}\eta_q\bigl(f_i(z_i)\bigr).
\]
The term $S=[d]$ is $T_q^{(d)}$. If $S\ne[d]$, fix $j\notin S$: the coordinates $z_i$ with $i\ne j$ are free and
$z_j$ is determined, so the inner sum equals $(q-1)^{d-1-|S|}\prod_{i\in S}\sum_{z\in\Fq^\times}\eta_q(f_i(z))$.
The polynomial $f_i$ has degree two, leading coefficient $a_ib_i$ and discriminant $(a_i-b_i)^2\ne0$, so
$\sum_{z\in\Fq}\eta_q(f_i(z))=-\eta_q(a_ib_i)$; removing the term $z=0$, which is $\eta_q(1)=1$,
\[
 \sum_{z\in\Fq^\times}\eta_q\bigl(f_i(z)\bigr)=-1-\varepsilon_i .
\]
This proves~(1).

\emph{Step 3: proper faces.} Let $\tau$ be the face with free set $S\ne[d]$ and signs $\sigma_i$. The origin is
not on $\tau$, so $(1-L)_\tau=-L_\tau$ and
\[
 L_\tau=\prod_{i\in S}l_i(X_i)\cdot\prod_{i\notin S,\ \sigma_i=1}X_i\cdot\prod_{i\notin S,\ \sigma_i=-1}\frac{\xi_i}{X_i}.
\]
On the torus $\bar L_\tau$ vanishes exactly when $\bar l_i(X_i)=0$ for some $i\in S$. By Step~1 the number of
$X_i\in\Fq^\times$ with $\bar l_i(X_i)\ne0$ is $q-1-(1+\varepsilon_i)=q-2-\varepsilon_i$, hence
\[
 N_\tau(q)=(q-1)^{d-|S|}\Bigl((q-1)^{|S|}-\prod_{i\in S}(q-2-\varepsilon_i)\Bigr),
\]
which is~(2). There are $2^{d-|S|}$ faces with free set $S$.

\emph{Step 4: the alternating sum.} By definition and by (1), (2),
\[
 \cN_r(1-L)=(-1)^d-(-1)^dN_\Delta(q)-\sum_{S\subsetneq[d]}(-1)^{|S|}\,2^{d-|S|}
 \Bigl((q-1)^d-(q-1)^{d-|S|}\prod_{i\in S}(q-2-\varepsilon_i)\Bigr).
\]
The right side is $(-1)^{d-1}T_q^{(d)}$ plus a polynomial in $q$ and the $\varepsilon_i$ with integer
coefficients; its value at $q=0$, the $\varepsilon_i$ being kept as indeterminates, is computed as follows. At
$q=0$,
\[
 N_\Delta-T_q^{(d)}\ \longmapsto\ \sum_{S\subsetneq[d]}(-1)^{d-1-|S|}(-1)^{|S|}\prod_{i\in S}(1+\varepsilon_i)
 =(-1)^{d-1}\Bigl(\prod_{i=1}^d(2+\varepsilon_i)-\prod_{i=1}^d(1+\varepsilon_i)\Bigr),
\]
since $\sum_{S\subseteq[d]}\prod_{i\in S}(1+\varepsilon_i)=\prod_i(2+\varepsilon_i)$; and
\[
 N_\tau\ \longmapsto\ (-1)^d-(-1)^{d-|S|}(-1)^{|S|}\prod_{i\in S}(2+\varepsilon_i)=(-1)^d\Bigl(1-\prod_{i\in S}(2+\varepsilon_i)\Bigr).
\]
The binomial identities
\[
 \sum_{S\subseteq[d]}(-1)^{|S|}2^{d-|S|}=1,\qquad
 \sum_{S\subseteq[d]}(-1)^{|S|}2^{d-|S|}\prod_{i\in S}(2+\varepsilon_i)=\prod_{i=1}^d\bigl(2-(2+\varepsilon_i)\bigr)
 =(-1)^d\prod_{i=1}^d\varepsilon_i
\]
give, after removing the terms $S=[d]$,
\[
 \sum_{S\subsetneq[d]}(-1)^{|S|}2^{d-|S|}\,N_\tau\ \longmapsto\ (-1)^d-1-\prod_i\varepsilon_i+\prod_i(2+\varepsilon_i).
\]
Altogether the value at $q=0$ of $\cN_r(1-L)-(-1)^{d-1}T_q^{(d)}$ is
\[
 (-1)^d+\prod_i(2+\varepsilon_i)-\prod_i(1+\varepsilon_i)-(-1)^d+1+\prod_i\varepsilon_i-\prod_i(2+\varepsilon_i)
 =1+\prod_i\varepsilon_i-\prod_i(1+\varepsilon_i)=-\sum_{j=1}^{d-1}e_j ,
\]
because $\prod_i(1+\varepsilon_i)=1+e_1+\dots+e_{d-1}+\prod_i\varepsilon_i$. A polynomial in $q$ whose value at
$q=0$ is $-\sum_je_j$ is $-\sum_je_j$ plus $q$ times a polynomial; this is~\eqref{eq:cubeN}.
\end{proof}

\begin{corollary}\label{cor:Zfamily}
Let $p$ be a good prime of the reciprocal four-row family and let $L$ be as in~\eqref{eq:family}. Then, for
every $r\ge1$,
\begin{equation}\label{eq:NvsW}
 \cN_r(1-L)\equiv\Tr(\Frob_p^r\mid W)\pmod{p^r},
\end{equation}
and there are finitely many algebraic numbers $\mu_j$ with $\vp(\mu_j)\ge1$ and integers $n_j$ such that
\begin{equation}\label{eq:Zfamily}
 Z_{1-L}(t)^{-1}=P_p(t)\cdot\prod_j(1-\mu_jt)^{n_j}.
\end{equation}
In particular the polynomial $Q_{1-L}$ of~\eqref{eq:Qf} is the product of the factors $1-\omega t$ of $P_p$ with
$\vp(\omega)<1$.
\end{corollary}

\begin{proof}
For $d=4$, \eqref{eq:cubeN} reads $\cN_r(1-L)=-T_q-e_1-e_2-e_3+q\,\Theta_r$. By~\eqref{eq:Cq}
and~\eqref{eq:traceW},
\[
 \Tr(\Frob_p^r\mid W)=-T_q-e_1-e_2-e_3-q\,e_2-u_r.
\]
Subtracting,
\begin{equation}\label{eq:difference}
 \cN_r(1-L)-\Tr(\Frob_p^r\mid W)=q\,\bigl(\Theta_r+e_2\bigr)+u_r,
\end{equation}
which is~\eqref{eq:NvsW}. As a function of $r$, every monomial $q^j\prod_{i\in S}\varepsilon_i$ is the $r$-th
power of $\pm p^j$, because $\varepsilon_i=\eta_p(\mathfrak{a}_i)^r$; and $u_r=\nu_1^r+\nu_2^r$
by \cref{prop:inputs}. Since $\Theta$ has integer
coefficients and does not depend on $r$, the right side of~\eqref{eq:difference} is $\sum_jn_j'\mu_j^r$ with integers $n_j'$ and with
$\mu_j$ among the numbers $\pm p^j$ ($j\ge1$), $\nu_1$, $\nu_2$, all of valuation at least one. Taking
$\exp\bigl(-\sum_r(\cdot)\,t^r/r\bigr)$ of both sides of $\cN_r(1-L)=\Tr(\Frob_p^r\mid W)+\sum_jn_j'\mu_j^r$
gives~\eqref{eq:Zfamily} with $n_j=n_j'$. The last assertion follows, since no $\mu_j$ has valuation less
than one.
\end{proof}

\subsection{Proof of Theorem~E}\label{ss:proofE}
The four parts of \cref{thm:E} are deduced in order; $A$ denotes $F$ or $B$, and $A(t)=\sum_{s\ge0}A_st^s$.

\begin{proof}[Proof of \cref{thm:E}]
The Laurent polynomial $L$ of~\eqref{eq:family} has Newton polytope $[-1,1]^4$, with the origin as its only
interior lattice point (\cref{lem:cube}), so $g=1$ and $J=\{0\}$. With $\Lambda=L$ the matrices of
\cref{thm:B} are the scalars $\varphi_s=\CT\sum_{k<p^s}L^k=\sum_{k<p^s}H_k=F_s$, and with $f=1-L$ the matrices
of \cref{thm:A} are $\alpha_s=\CT\bigl((1-L)^{p^s-1}\bigr)=B_s$. Here $\CT(L^k)=\prod_i\CT(l_i^k)$ because the
variables are separated, and $\CT\bigl((X+b+c/X)^k\bigr)=[z^k](z^2+bz+c)^k=T_k(b,c)$.

\emph{Part (1).} By \cref{thm:A} for $A=B$ and by \cref{thm:B} for $A=F$, $b_r(A)\equiv\cN_r(1-L)$ modulo $p^r$;
by~\eqref{eq:brscalar} the left side is $rA_r-\sum_{j<r}b_j(A)A_{r-j}$, and by~\eqref{eq:NvsW} the right side is
congruent to $\Tr(\Frob_p^r\mid W)$.

\emph{Part (2).} Let $Q=Q_{1-L}$. By \cref{cor:Zfamily}, $P_p=Q\cdot G$ with
$G(t)=\prod_{\vp(\omega)\ge1}(1-\omega t)$, the product being over the reciprocal roots of $P_p$ of slope at
least one. The coefficient of $t^j$ in $G$ is, up to sign, an elementary symmetric function of degree $j$ in
numbers of valuation at least one, and it lies in $\Qp$ because $P_p$ and $Q$ have coefficients in $\Qp$; hence
$G\in1+pt\,\Zp[pt]$. By \cref{thm:C}(2), $A(t)Q(t)\in1+pt\,\Zp[[pt]]$. The set $\Zp[[pt]]$ of power series
$\sum_sc_st^s$ with $\vp(c_s)\ge s$ is a ring, so
\[
 A(t)\,P_p(t)=\bigl(A(t)Q(t)\bigr)\,G(t)\in1+pt\,\Zp[[pt]].
\]
The coefficient of $t^s$ on the left is $\sum_{i=0}^{10}c_iA_{s-i}$; it is divisible by $p^s$, which
is~\eqref{eq:orderten}.

\emph{Part (3).} Let $k$ be the height of \cref{thm:D} for the sequence $A$. By \cref{thm:D}(1) and
\cref{cor:Zfamily}, $P_p$ has exactly $k$ reciprocal roots of slope less than one if $k<\infty$, all of slope
$(k-1)/k$, and none if $k=\infty$. By \cref{prop:inputs}(1) the slopes are symmetric under $s\mapsto3-s$; so
there are $k$ roots of slope $3-(k-1)/k=(2k+1)/k>2$, the other $10-2k$ slopes lie in $[1,2]$, and $k\le5$. It
remains to identify $k$. For $1\le h\le k$ every composition of $h$ with at least two parts
uses indices strictly below $k$. Its product is divisible by $p^h$, whence $A_h\equiv I_h$ modulo
$p^h$. Moreover $P_p(t)=(1-I(t))V(t)$ with $V=G/U\in 1+pt\Zp[[pt]]$ by the proof of
\cref{thm:C} and part~(2). Thus $c_h\equiv-I_h$ modulo $p^h$ for these same indices. This proves both
coefficient tests at every good prime. For the trace test assume $p\ge7$. By \cref{thm:D}(3) and part~(1),
\[
 w_h\equiv b_h(A)\equiv h\,I_h\pmod{p^h}\qquad(1\le h\le k).
\]
If $k<\infty$, then $k\le5<p$, so $\vp(kI_k)=k-1$ and $\vp(w_k)=k-1$, while for $h<k$ one has
$\vp(hI_h)\ge h$ and $\vp(w_h)\ge h$: thus $k$ is the least $h\le5$ with $\vp(w_h)=h-1$. If $k=\infty$, the
congruence holds for all $h$ and $\vp(I_h)\ge h$, so $\vp(w_h)\ge h$ for all $h$ and there is no such $h$. The
valuations of $F_{kt}$ and $B_{kt}$ are given by \cref{thm:D}(2).

\emph{Part (4).} If $p\nmid w_1$ then $k=1$ by part~(3), which for $k=1$ needs no assumption on $p$ since
$b_1=A_1=I_1$. By \cref{thm:D}(4), $A_s$ is a unit and $A_s\equiv\omega A_{s-1}$ modulo $p^s$, where
$Q(t)=1-\omega t$; by \cref{cor:Zfamily}, $\omega$ is the unique reciprocal root of $P_p$ of slope less than
one, that is, the unit root $\alpha_p$.

\emph{The identity~\eqref{eq:drows}.} For $d$ rows, \cref{thm:A,thm:B} give $b_r(A)\equiv\cN_r(1-L)$ modulo
$p^r$ for both sequences, and~\eqref{eq:cubeN} gives $\cN_r(1-L)\equiv(-1)^{d-1}T_q^{(d)}-\sum_{j=1}^{d-1}e_j$
modulo $q=p^r$.
\end{proof}

\begin{remark}\label{rem:sharp}
The modulus $p^s$ in \cref{thm:E}(4) is the natural one: by \cref{thm:C}(2) the quotient $A_s/A_{s-1}$ differs
from $\alpha_p$ by the coefficients of a series in $1+pt\,\Zp[[pt]]$, and nothing forces these to vanish
modulo $p^{s+1}$. For the fibre $\lift$ and $p=11$ one finds $\alpha_{11}\equiv61$, $F_1\equiv72$ and
$B_1\equiv17$ modulo $11^2$, so the congruence $A_1\equiv\alpha_p$ fails modulo $p^2$ for both sequences
(\cref{tab:unitroot}).
\end{remark}

\subsection{Rows over an arbitrary finite field}\label{ss:allrows}

The finite-field argument also applies to the family itself. For odd $Q=p^a$ choose four pairs of
distinct nonzero elements of $\FF_Q$ satisfying $\prod_i a_i b_i=1$ and $\prod_i s_i\ne1$ for every
transversal choice. Lift all entries by their Teichm\"uller representatives to $\mathbf W(\FF_Q)$. Define
$F_s,B_s$ by the same truncations at $p^s$ as in \cref{ss:thmE}. Use the minus summand $W$ over
$\FF_Q$ and put $P_W(T)=\det(1-T\Frob_Q\mid W)=\sum c_i T^i$.

\begin{corollary}\label{cor:rowsQ}
For $A=F$ or $B$ let $S$ be as in \cref{thm:F}. Then
\[
 -[T^r]\,T S'(T)/S(T)\equiv\Tr(\Frob_Q^r\mid W)\pmod {p^{ar}},
\]
\[
 \sum_{i=0}^{10} c_i A_{s-ai}\equiv0\pmod{p^{s-a+1}\mathcal O}\quad(s\ge a)
\]
where $A_j=0$ for $j<0$. The first $h\in\{1,\ldots,5\}$ with $\vp(A_h)=h-1$ is the first with
$\vp(c_h)=a(h-1)$, with both tests allowing no such $h$. The slope classification of
\cref{thm:E}(3) holds for normalised slopes. In the unit-root case the unique unit root $\omega$ satisfies
$A_s/A_{s-a}\equiv\omega\pmod{p^{s-a+1}\mathcal O}$ for $s\ge a$.
\end{corollary}

\begin{proof}
The Teichm\"uller lifts preserve the reciprocal product and avoid the excluded divisors. Thus the same
smooth proper model and projectors used in \cref{prop:inputs} apply over $\mathcal O$. The lifts are
algebraic roots of unity, so the Hodge numbers can still be read on the complex fibre. In crystalline
comparison the Frobenius is now semilinear and its $a$-th power gives the polynomial over $\FF_Q$.
The subspace of any given slope for that power is stable under the semilinear Frobenius, as in
\cref{sec:finite}. On such a subspace $t_N$ is the valuation of the determinant of the $a$-th power
divided by $a$. Hence all normalised slopes of the plus part are at least one. The untwisted count still
gives trace $-\widetilde C_{Q^r}$ on the sum by \cite[Proposition~7.1]{SL9}. The proof of \cref{lem:cube} uses only
the odd finite field and gives the same congruence modulo $Q^r$. In fact that counting argument for
\eqref{eq:drows} works for any number of rows over $\FF_Q$, with the logarithmic derivative of
\cref{thm:F}(1) in place of $b_r(A)$ and no reciprocity requirement.

By \cref{thm:F} and comparison on $|T|<p^a$, the part of $P_W$ below slope one is $P$. Its complementary
factor has coefficient valuations at least $ai$ in degree $i$. Multiplying the entrywise recurrence in
\cref{thm:F}(2) by that factor preserves precision $s-a+1$, giving the stated recurrence.
Duality pairs $\lambda$ and $3-\lambda$, so finite height $k$ is at most five. For $0<h<k$ the valuation
of $c_h$ is at least $ah(k-1)/k>a(h-1)$. At $h=k$ the product of the $k$ small roots gives the unique
term of least valuation, equal to $a(k-1)$. At infinite height $\vp(c_h)\ge ah$ throughout. Finally in
height one all $A_j$ are units, and the entrywise recurrence for $P=1-\omega T$ gives the ratio.
\end{proof}

\subsection{Numerical verification}\label{ss:numerics}
The statements of \cref{thm:E} were tested for the rational fibre $\lift$; the programs are described in
\cref{sec:code}. The exact traces $w_r=\Tr(\Frob_p^r\mid W)$, $1\le r\le5$, were computed from the character
sums~\eqref{eq:Tq} and their norm-one analogues, by a method independent of the constant terms, for
$11\le p\le43$; in each case $w_r+q\,a_q(E)=-\widetilde C_q$ was confirmed with $a_q(E)$ obtained by counting points on
$E\colon y^2=\tfrac{10}{7}x(x-1)(x-\tfrac{35}{3})$, the resulting polynomial $P_p$ has integer coefficients,
and its ten reciprocal roots have absolute value $p^{3/2}$ (checked exactly, by Sturm sequences).

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrrrl@{}}
\toprule
$p$ & $w_1\bmod p^2$ & $F_1\bmod p^2$ & $B_1\bmod p^2$ & $\alpha_p\bmod p^2$ & $(w_1,w_2,w_3)\bmod(p,p^2,p^3)$\\
\midrule
$11$ & $94$ & $72$ & $17$ & $61$ & $(6,\ 91,\ 953)$\\
$13$ & $155$ & $116$ & $155$ & $38$ & $(12,\ 92,\ 1806)$\\
$17$ & $287$ & $270$ & $287$ & $219$ & $(15,\ 276,\ 3800)$\\
$19$ & $96$ & $153$ & $58$ & $305$ & $(1,\ 248,\ 3079)$\\
$23$ & $361$ & $499$ & $177$ & $338$ & $(16,\ 509,\ 4878)$\\
$29$ & $691$ & $169$ & $111$ & $662$ & $(24,\ 83,\ 15419)$\\
$31$ & $232$ & $232$ & $418$ & $604$ & $(15,\ 597,\ 1174)$\\
\bottomrule
\end{tabular}
\caption{The fibre $\lift$: first truncations and the unit root modulo $p^2$, and the traces to the
precision of \cref{thm:E}(1). In every row $w_1\equiv F_1\equiv B_1\equiv\alpha_p$ modulo $p$, and the last
column equals $(b_1(A),b_2(A),b_3(A))$ modulo $(p,p^2,p^3)$ for $A=F$ and for $A=B$.}\label{tab:unitroot}
\end{table}

For the primes of \cref{tab:unitroot} the following were verified, with $S=4$ for $p\le13$ and $S=3$
otherwise: the congruence of part~(1) for $r\le S$ and both sequences; the order-ten
congruence~\eqref{eq:orderten} for $s\le S$; the congruences $F_s/F_{s-1}\equiv B_s/B_{s-1}\equiv\alpha_p$
modulo $p^s$ for $s\le S$, the unit root $\alpha_p$ being computed from $P_p$ by Hensel's lemma; and
$\vp(I_h)\ge h-1$ for $h\le S$, with equality at $h=1$. The congruence modulo $p^{s+1}$ fails in most cases,
in agreement with \cref{rem:sharp}.

\emph{Height one and higher height.} By part~(1) and the height test, $W$ has a unit root exactly when
$F_1=\sum_{k<p}H_k$ is a unit. This test alone does not identify the intermediate slopes. Among the $9588$ primes $11\le p\le100\,000$ the unit-root condition fails only for $p=2693$.
A shorter second computation uses the following symmetry for any number of reciprocal rows. With
$m=(p-1)/2$ and $0\le k<p$, the generating function for a row gives
\[
 T_k(b_i',\xi_i)\equiv[z^k]\big((1-a_i z)(1-b_i z)\big)^m\pmod p.
\]
Indeed $\sum_{k\ge0}T_k(b,c)z^k=\CT(1-z(X+b+c/X))^{-1}=((1-bz)^2-4cz^2)^{-1/2}$ by the
central binomial expansion. Up to degree $p-1$ one may replace the exponent $-1/2$ by $m$ modulo $p$,
as all binomial denominators are units. For $D_i(z)=1-2b_i'z+\mathfrak{a}_i z^2$ one has
$z^2D_i(1/z)=\mathfrak{a}_iD_i(z/\mathfrak{a}_i)$. Thus $T_{p-1-k}\equiv \mathfrak{a}_i^{m-k}T_k$ for each row, and
$\prod_i\mathfrak{a}_i=1$ gives
\[
 H_{p-1-k}\equiv H_k,\qquad F_1\equiv 2\sum_{k=0}^{m-1}H_k+H_m \pmod p .
\]
This identity reduces the range of the recurrence by half. At the exceptional prime $p=2693$, the exact traces are
\[
 w_1=91\,562=34\cdot2693,\qquad w_2=11\,559\,158\,514=2693\cdot4\,292\,298,\qquad 2693\nmid4\,292\,298,
\]
so $\vp(w_1)=1$ and $\vp(w_2)=1$: by \cref{thm:E}(3) the height is $k=2$, the polynomial $P_{2693}$ has two
reciprocal roots of slope $\tfrac12$, two of slope $\tfrac52$ and six of slopes in $[1,2]$, and
$\vp(F_{2t})=\vp(B_{2t})=t$ for all $t\ge1$.

\subsection{A check of height two without character sums}\label{ss:fast}

The coefficient test in \cref{thm:E} gives a second way to certify the exceptional height.
For a row $l(X)=X+b+c/X$ put $u=T_p(b,c)$, $v=c^p$,
$U(X)=X+u+v/X$ and $R=(l(X)^p-U(X^p))/p$. Then $R$ is integral with support in
$[-p+1,p-1]\setminus\{0\}$ by reduction modulo $p$ and the three exact coefficients at $0,\pm p$.
Writing $\mathcal C_p\sum a_i X^i=\sum a_{pi}X^i$, we have for every precision $d\ge1$ and $m\ge0$
\[
 T_{mp}(b,c)\equiv
 \sum_{j=0}^{\min(m,d-1)}p^j\binom mj\CT\bigl(\mathcal C_p(R^j)U^{m-j}\bigr)\pmod{p^d}.
\]
Indeed expand $(U(X^p)+pR)^m$ and keep exponents divisible by $p$ in the $R$-powers when taking
the constant term. The term $j=1$ vanishes identically. For $d=3$, $m\ge2$, set $r_i=[X^{pi}]R^2$
and $D_h=T_h(u,v)$. The correction to $D_m$ is
\[
 p^2\binom m2\left(r_0D_{m-2}+(r_{-1}+v r_1)\frac{D_{m-1}-uD_{m-2}}{2v}\right)\pmod{p^3}
\]
when $2v$ is a unit. In fact $\mathcal C_p(R^2)$ has only the exponents $0,\pm1$ and
$[X^{-1}]U^{m-2}=v[X]U^{m-2}$ by $X\mapsto v/X$. Multiplication by $U$ gives the displayed quotient.

Compute $u$ directly by the multinomial expansion of $l^p$. At the multiples of $p$ below $p^2$
use this formula with $m<p$. At the other indices use the recurrence from the generating function,
\[
 jT_j=(2j-1)bT_{j-1}-(j-1)(b^2-4c)T_{j-2},\qquad T_0=1,\quad T_1=b .
\]
The divisions for $D_m$ and for these remaining $T_j$ are all by units. For $B_s$ the binomial weights
are $\prod_{j=1}^k(1-p^s/j)$, cancelling powers of $p$ in each fraction first. At $p=2693$ this gives
\[
\begin{array}{c|rr}
 s & F_s\bmod p^3 & B_s\bmod p^3\\ \hline
 1 &17\,194\,708\,052&2\,260\,035\,618\\
 2 &4\,387\,147\,449&2\,450\,796\,966
\end{array}
\]
Thus $F_1\equiv B_1\equiv0\pmod p$ and $F_2/p\equiv B_2/p\equiv2521\pmod p$, proving height two
independently of the exact values of $w_1,w_2$.

\section*{Open question}
\begin{question}
For the fixed reciprocal fibre $\lift$, which of the exceptional
heights $2,3,4,5,\infty$ occur for infinitely many good primes?
The coefficient tests in \cref{thm:E} decide the height one prime
at a time. They give no distribution theorem.
\end{question}

\section{Code and reproducibility}\label{sec:code}
The reproducibility supplement \cite{CodeZenodo} has the reserved
Zenodo DOI \href{https://doi.org/10.5281/zenodo.25883857}{10.5281/zenodo.25883857}. The DOI becomes
active upon publication of the deposit.
\par\smallskip
The accompanying archive includes the sources, data and run logs. The programs use
Python~3 (including \texttt{numpy}, \texttt{scipy}, \texttt{sympy},
\texttt{numba}, \texttt{gmpy2} and \texttt{python-flint}), C\texttt{++}17
and standard integer-arithmetic libraries. The general theorems are proved independently
of the computations. The explicit examples and finite scans in \cref{ss:numerics} use the programs.

\begin{itemize}
\item \file{circular_general.py} tests \cref{thm:A,thm:B,thm:C,thm:D} on $89$ cases: trinomials, reflexive
 polygons with random coefficients, polygons with two interior points, a simplex and a cube in dimension
 three, and reductions that are degenerate at vertices; the primes are $3,5,7,11$ and the precision is up to
 $p^5$. For each case the matrices $\alpha_s$ or $\varphi_s$ are obtained by powering the Laurent polynomial
 modulo $p^r$, the numbers $\cN_r(f)$ by exhaustive point counts over $\FF_{p^r}$ on every face, and the two
 sides of~\eqref{eq:thmA} and~\eqref{eq:thmB} are compared; the valuations of the block coefficients $I_h$ and
 the height are recorded. All $89$ cases pass.
\item \file{toricrows.cpp} and \file{frobpoly.py} give a direct numerical check of the traces of $\Frob_p^r$, $r\le5$, on the
 rank-ten factor $W$ and on the elliptic factor from the character sums $T_q$ and their norm-one analogues,
 by cyclic convolutions over $\FF_q^\times$ and over the norm-one group of $\FF_{q^2}$; they check the
 elliptic identity~\eqref{eq:elliptictrace}, the integrality of Newton's identities and the Weil bound.
 The independent integer calculation of all fifty split sums and reconstruction
 of both sets of local polynomials are in the exact convolution supplement. The rounded Fourier
 convolutions alone are not used as an exact certificate.
\item \file{sevenlines_periods.py} computes the truncations $F_s$ and $B_s$ of~\eqref{eq:family} modulo
 $p^{S+1}$ and checks the four parts of \cref{thm:E} against the output of \file{frobpoly.py}; it produces
 \cref{tab:unitroot}.
\item \file{ordinary_scan.py} computes $F_1$ modulo $p$ for all primes $11\le p\le40\,000$.
\item \file{half_scan.cpp} uses the reciprocal symmetry of $H_k$ up to $p=100\,000$ (inclusive upper
 bound on the primes). The $9588$ primes give a single zero, at $2693$. For the first $50$ primes in the
 scan, through $251$, the terms are also checked by direct binomial convolutions.
\item \file{verify_finite_fields.py} checks the trace and matrix congruences of \cref{thm:F} for $44$
 examples over $\FF_4$ and $99$ over $\FF_9$, with zero, one or two interior points. It also tests a
 height-two plane cubic over $\FF_4$, where both the extension degree and the height are divisible by $p$.
\item \file{nonordinary_2693.py} computes $F_1,F_2,B_1,B_2$ modulo $2693^3$ by a division-free recurrence and
 compares them with the exact traces $w_1,w_2$.
\item \file{height_two.cpp} recomputes all four residues modulo $2693^3$ using the expansion of
 \cref{ss:fast} and the original rational rows. Its exact products use the compiler's signed
 $128$-bit integer extension.
\end{itemize}

\section*{Preparation and reproducibility}
OpenAI ChatGPT and Codex assisted with mathematical development,
drafting, computational tests and review. The accompanying archive
separates finite computations from proof dependencies. These arguments
have not been formally verified.

\end{document}